\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,booktabs}
\usepackage{array}
\usepackage{float}
\usepackage{needspace}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric,fit,calc,patterns,backgrounds}

\definecolor{linkblue}{RGB}{0,70,170}
\definecolor{okgreen}{RGB}{27,120,55}
\definecolor{okgreenfill}{RGB}{235,250,232}
\definecolor{failred}{RGB}{165,20,35}
\definecolor{failredfill}{RGB}{235,162,162}
\definecolor{opengrey}{RGB}{95,95,100}
\definecolor{opengreyfill}{RGB}{212,212,216}

\usepackage[colorlinks=true,urlcolor=linkblue,linkcolor=black,citecolor=black]{hyperref}
\usepackage[all]{hypcap}
\hypersetup{pdftitle={Dynamic Non-Commutative Proofs Beat Static Certificates; Rich-Gate Frege Trades Space},pdfauthor={Dave Goel}}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\E}{\mathbb{E}}

\newcommand{\one}{\mathbf{1}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\Unif}{\mathrm{Unif}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dom}{\operatorname{dom}}
\newcommand{\blk}{\operatorname{blk}}
\newcommand{\Sat}{\operatorname{Sat}}
\newcommand{\PC}{\mathrm{PC}}
\newcommand{\NCPC}{\mathrm{NC\text{-}PC}}
\newcommand{\NCNS}{\mathrm{NC\text{-}NS}}
\newcommand{\GIP}{\mathrm{GIP}}
\newcommand{\IP}{\mathrm{IP}}
\newcommand{\LTF}{\mathrm{LTF}}
\newcommand{\Tseitin}{\mathrm{Tseitin}}

\newcommand{\paperversion}{1.31}
\newcommand{\paperdate}{December 4, 2026}
\newcommand{\paperfirstdate}{November 30, 2026}

\title[Dynamic Non-Commutative Proofs; Rich-Gate Frege Space]{Dynamic Non-Commutative Proofs Beat Static Certificates; Rich-Gate Frege Trades Space}
\author{Dave Goel}

\gdef\fnone{\raggedright Self-contained companion paper presenting the non-commutative algebraic and rich-gate Frege space lower bounds first announced on November 30, 2026 in the broader archive article~\cite{GoelArchive}: \url{https://hexagonmath.org/2611.01491}\spacefactor=3000 }
\gdef\fntwo{\raggedright Theorems~\ref{thm:nc-pc-ns} and~\ref{thm:frege-space} (together with Lemmas~\ref{lem:peter-weyl} and~\ref{lem:ltf-lindsey}) are proved in Lean~4 from Lean's three standard axioms alone, checked with lake comparator using nanoda 0.4.32, and registered on Palomar (\url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-03-000017&version=1}); Lean source: \url{https://github.com/david44hello/paper_proof-complexity-lower-bounds/tree/v3.11/lean}\spacefactor=3000 }

\skip\footins=7pt plus 11pt minus 3pt

\begin{document}

\maketitle\footnotetext[1]{\fnone}\footnotetext[2]{\fntwo}
\vspace{-12pt}

\begin{center}
\footnotesize First version: \paperfirstdate. This version (\paperversion): \paperdate.
\end{center}

\begin{abstract}
We prove two unconditional lower-bound theorems in algebraic and space-bounded proof complexity, establishing when step-by-step proofs outperform one-shot certificates and when rich semantic proofs must trade working memory against input axiom loads.

First, over every nonzero associative ring with~$1$, we construct a small system of non-commutative polynomial equations that admits a quadratic-degree, polynomial-size step-by-step refutation in left polynomial calculus yet forces exponentially many written-out monomials in every static two-sided Nullstellensatz certificate. Over every field (including characteristic~$2$), we also separate commutative from non-commutative refutability, give an exact degree-preserving commutator simulation with explicit monomial-sum overhead, and establish sharp one-sided versus two-sided degree dichotomies. Second, for full-erasure semantic Frege systems whose lines combine either multiparty (number-on-forehead) group-product gates over finite bounded-dimension or finite and infinite virtually-abelian groups, or unbounded-weight real halfspaces and modular congruences, we prove explicit space--download trade-offs on lifted formulas and linear decision-DAG depth lower bounds in the group cases, separating these rich-gate systems from constant-space polynomial calculus over~$\F_2$.\footnotemark[1] These results are verified in Lean.\footnotemark[2]
\end{abstract}

\section{Introduction}\label{sec:intro}

Since Cook and Reckhow~\cite{CR79} formulated propositional proof complexity as the structural program for separating $\mathsf{NP}$ from $\mathsf{coNP}$, the field has mapped a rich hierarchy of algebraic and space-bounded proof systems---surveyed by Kraj\'{i}\v{c}ek~\cite{Kra19}, Razborov~\cite{Raz16}, Nordstr\"om~\cite{Nor13}, and Fleming, Kothari, and Pitassi~\cite{FKP19}. Two foundational axes govern proof power across this hierarchy: the gap between \emph{dynamic} (line-by-line) and \emph{static} (one-shot) algebraic reasoning, and the trade-off between \emph{working memory} (proof space) and \emph{input loads} (axiom downloads) when proof lines can compute expressive non-Boolean or geometric predicates.

\begin{figure}[p]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  font=\footnotesize,
  solved/.style={draw=okgreen!85!black, solid, rounded corners=2.5pt, line width=0.95pt, fill=okgreenfill, align=center, inner sep=4pt},
  openbox/.style={draw=opengrey, dashed, rounded corners=2.5pt, line width=0.9pt, fill=opengreyfill, align=center, inner sep=4pt},
  arr/.style={-{Stealth[length=2.2mm]}, line width=0.95pt, draw=black!75}
]

\node[draw=black!35, rounded corners=2.5pt, fill=black!2, inner sep=3.5pt] (legend) at (0, 10.38) {%
  \tikz[baseline=-0.5ex]{\draw[okgreen!85!black, solid, line width=0.95pt, fill=okgreenfill, rounded corners=1.2pt] (0,-0.12) rectangle (0.48,0.16);}~%
  \textbf{Green (solid) = solved / proved}\qquad\quad
  \tikz[baseline=-0.5ex]{\draw[opengrey, dashed, line width=0.9pt, fill=opengreyfill, rounded corners=1.2pt] (0,-0.12) rectangle (0.48,0.16);}~%
  \textbf{Gray (dashed) = open before this paper}%
};

\draw[black!50, rounded corners=3.5pt, line width=0.65pt, fill=white] (-7.95, 2.05) rectangle (7.95, 9.75);
\node[font=\footnotesize\bfseries, anchor=west] at (-7.70, 9.42) {\textsf{(A) Non-Commutative Algebraic Proof Systems (Theorem~\ref{thm:nc-pc-ns}, Section~\ref{sec:nc-pc-ns})}};

\node[font=\scriptsize\bfseries, text=black!75, anchor=west] at (-7.70, 8.82) {BEFORE};
\node[font=\scriptsize\bfseries, text=okgreen!80!black, anchor=west] at (-7.70, 5.02) {AFTER};

\node[solved, minimum width=4.85cm, minimum height=2.52cm] (a_b1) at (-5.20, 7.25) {};
\node[font=\scriptsize\bfseries, text=okgreen!80!black] at (-5.20, 8.20) {Comm.\ PC/NS \& Formulas};
\node[font=\scriptsize, align=center] at (-5.20, 7.45) {Known baselines~\cite{BIKPP94,CEI96,Nis91,LTW18}:\\commuting PC/NS degree \&\\NC formula proofs over fields};
\node[font=\scriptsize\bfseries, text=okgreen!80!black] at (-5.20, 6.32) {Established (kept green)};

\node[openbox, minimum width=4.85cm, minimum height=2.52cm] (a_b2) at (0.0, 7.25) {};
\node[font=\scriptsize\bfseries, text=opengrey!90!black] at (0.0, 8.20) {Dynamic vs.\ Static (Ring $R$)};
\node[font=\Large\bfseries, text=opengrey!90!black] at (0.0, 7.35) {?};
\node[font=\scriptsize, align=center] at (0.0, 6.52) {$\NCPC^{\mathrm{left}}/R$ vs.\ $\NCNS^{\text{2-sided}}/R$\\monomial gap over any ring $R$};

\node[openbox, minimum width=4.85cm, minimum height=2.52cm] (a_b3) at (5.20, 7.25) {};
\node[font=\scriptsize\bfseries, text=opengrey!90!black] at (5.20, 8.20) {All-Field \& 1-/2-Sided Gaps};
\node[font=\Large\bfseries, text=opengrey!90!black] at (5.20, 7.35) {?};
\node[font=\scriptsize, align=center] at (5.20, 6.52) {Uniform $\operatorname{char}\F{=}2$ separation,\\simulation cost \& side gaps};

\draw[arr, draw=okgreen!80!black] (a_b1.south) -- node[right=2pt, font=\scriptsize, text=okgreen!80!black] {preserved} (-5.20, 4.86);
\draw[arr] (a_b2.south) -- node[right=2pt, font=\scriptsize\bfseries] {Thm.~\ref{thm:nc-pc-ns}(3)} (0.0, 4.86);
\draw[arr] (a_b3.south) -- node[right=2pt, font=\scriptsize\bfseries] {Thm.~\ref{thm:nc-pc-ns}(1)--(2)} (5.20, 4.86);

\node[solved, minimum width=4.85cm, minimum height=2.52cm] (a_a1) at (-5.20, 3.60) {};
\node[font=\scriptsize\bfseries, text=okgreen!80!black] at (-5.20, 4.55) {Comm.\ PC/NS \& Formulas};
\node[font=\scriptsize, align=center] at (-5.20, 3.78) {Preserved baseline~\cite{BIKPP94,CEI96,Nis91,LTW18}\\(commuting $(a_1{+}\dots{+}a_k)^n$\\has only $O_k(n^{k-1})$ terms)};
\node[font=\scriptsize\bfseries, text=okgreen!80!black] at (-5.20, 2.66) {Solved baseline};

\node[solved, minimum width=4.85cm, minimum height=2.52cm] (a_a2) at (0.0, 3.60) {};
\node[font=\scriptsize\bfseries, text=okgreen!80!black] at (0.0, 4.55) {NEW: Ring-Universal Gap};
\begin{scope}[shift={(-1.75, 3.04)}]
  \draw[->, black!70, line width=0.6pt] (0,0) -- (3.50,0);
  \draw[->, black!70, line width=0.6pt] (0,0) -- (0,1.16);
  \draw[failred, line width=1.25pt, dashed] (0.15,0.14) .. controls (1.45,0.26) and (2.35,0.60) .. (3.20,1.10);
  \draw[okgreen!85!black, line width=1.3pt] (0.15,0.18) -- (3.20,0.38);
  \node[font=\scriptsize\bfseries, text=failred!85!black, anchor=west] at (0.15, 0.94) {Static $\ge k^n$};
  \node[font=\scriptsize\bfseries, text=okgreen!80!black, anchor=east] at (3.42, 0.16) {Dyn.\ $O(k^2 n)$};
\end{scope}
\node[font=\scriptsize] at (0.0, 2.62) {Deg.\ $2$ vs.\ $\ge n{+}1$ (every $R\neq 0$)};

\node[solved, minimum width=4.85cm, minimum height=2.52cm] (a_a3) at (5.20, 3.60) {};
\node[font=\scriptsize\bfseries, text=okgreen!80!black] at (5.20, 4.55) {NEW: All-Field Dichotomies};
\node[draw=okgreen!65!black, fill=white, rounded corners=1.5pt, inner sep=2.5pt, font=\scriptsize, align=center] at (5.20, 3.62) {%
  $\PC{=}0$ vs.\ $\NCPC{=}\infty$ (all $\F$)\\[-1pt]
  1-sided $\infty$ vs.\ 2-sided $3$\\[-1pt]
  $\deg d$ vs.\ $(d{-}1)n{+}1$%
};
\node[font=\scriptsize] at (5.20, 2.62) {$M_2(\overline{\F})$ + exact $\mathcal{C}_n$ simulation};

\draw[black!50, rounded corners=3.5pt, line width=0.65pt, fill=white] (-7.95, -6.20) rectangle (7.95, 1.50);
\node[font=\footnotesize\bfseries, anchor=west] at (-7.70, 1.18) {\textsf{(B) Full-Erasure Rich-Gate Semantic Frege Space \& DAG Depth (Theorem~\ref{thm:frege-space}, Section~\ref{sec:frege-space})}};

\node[font=\scriptsize\bfseries, text=black!75, anchor=west] at (-7.70, 0.58) {BEFORE};
\node[font=\scriptsize\bfseries, text=okgreen!80!black, anchor=west] at (-7.70, -3.22) {AFTER};

\node[solved, minimum width=4.85cm, minimum height=2.52cm] (b_b1) at (-5.20, -0.98) {};
\node[font=\scriptsize\bfseries, text=okgreen!80!black] at (-5.20, -0.02) {Low-CC \& Bounded-Wt.\ CP};
\node[font=\scriptsize, align=center] at (-5.20, -0.78) {Known baselines~\cite{GPT15,HN12,GooP18}:\\unbounded CP has space~$5$;\\2-party low-CC length--space};
\node[font=\scriptsize\bfseries, text=okgreen!80!black] at (-5.20, -1.90) {Established (kept green)};

\node[openbox, minimum width=4.85cm, minimum height=2.52cm] (b_b2) at (0.0, -0.98) {};
\node[font=\scriptsize\bfseries, text=opengrey!90!black] at (0.0, -0.02) {Multiparty Group Gates $\mathcal{G}_D$};
\node[font=\Large\bfseries, text=opengrey!90!black] at (0.0, -0.88) {?};
\node[font=\scriptsize, align=center] at (0.0, -1.72) {$|G|$-free space--download \&\\$T{=}\infty$ DAG depth (fin./virt.-ab.)};

\node[openbox, minimum width=4.85cm, minimum height=2.52cm] (b_b3) at (5.20, -0.98) {};
\node[font=\scriptsize\bfseries, text=opengrey!90!black] at (5.20, -0.02) {Halfspaces + Mod-$q$ vs.\ $\PC/\F_2$};
\node[font=\Large\bfseries, text=opengrey!90!black] at (5.20, -0.88) {?};
\node[font=\scriptsize, align=center] at (5.20, -1.72) {Closed-form download trade-off\\(zero internal-step cap) vs.\ $\PC/\F_2$};

\draw[arr, draw=okgreen!80!black] (b_b1.south) -- node[right=2pt, font=\scriptsize, text=okgreen!80!black] {preserved} (-5.20, -3.38);
\draw[arr] (b_b2.south) -- node[right=2pt, font=\scriptsize\bfseries] {Thm.~\ref{thm:frege-space}(a)} (0.0, -3.38);
\draw[arr] (b_b3.south) -- node[right=2pt, font=\scriptsize\bfseries] {Thm.~\ref{thm:frege-space}(b)} (5.20, -3.38);

\node[solved, minimum width=4.85cm, minimum height=2.52cm] (b_a1) at (-5.20, -4.64) {};
\node[font=\scriptsize\bfseries, text=okgreen!80!black] at (-5.20, -3.68) {Low-CC \& Bounded-Wt.\ CP};
\node[font=\scriptsize, align=center] at (-5.20, -4.46) {Preserved baseline~\cite{GPT15,HN12,GooP18}\\(explains why download count $T_{\mathrm{dl}}$\\must enter the space trade-off)};
\node[font=\scriptsize\bfseries, text=okgreen!80!black] at (-5.20, -5.58) {Solved baseline};

\node[solved, minimum width=4.85cm, minimum height=2.52cm] (b_a2) at (0.0, -4.64) {};
\node[font=\scriptsize\bfseries, text=okgreen!80!black] at (0.0, -3.68) {NEW: $|G|$-Free Space \& Depth};
\begin{scope}[shift={(-1.75, -5.18)}]
  \fill[failredfill!65] (0.05,0.05) -- (0.05,0.92) -- (2.50,0.05) -- cycle;
  \draw[->, black!70, line width=0.6pt] (0,0) -- (3.50,0);
  \draw[->, black!70, line width=0.6pt] (0,0) -- (0,1.12);
  \draw[okgreen!85!black, line width=1.25pt] (0.05,0.92) -- (2.50,0.05);
  \node[font=\scriptsize, text=failred!80!black] at (0.82, 0.28) {ruled out};
  \node[font=\scriptsize\bfseries, text=okgreen!80!black, anchor=west] at (1.28, 0.84) {$S_{\mathrm{grp}} {+} \log T_{\mathrm{dl}}$};
  \node[font=\scriptsize, anchor=east] at (3.48, 0.22) {$\log T_{\mathrm{dl}}$};
\end{scope}
\node[font=\scriptsize] at (0.0, -5.62) {Peter--Weyl; DAG $d_{\mathrm{grp}}{=}\Omega_d(K)$};

\node[solved, minimum width=4.85cm, minimum height=2.52cm] (b_a3) at (5.20, -4.64) {};
\node[font=\scriptsize\bfseries, text=okgreen!80!black] at (5.20, -3.68) {NEW: Halfspaces + Mod-$q$};
\begin{scope}[shift={(3.45, -5.08)}]
  \draw[black!65, line width=0.6pt] (0,0) -- (3.50,0);
  \fill[okgreen!80!black] (0.45,0) rectangle (1.35,0.22);
  \fill[failred!75!black] (2.10,0) rectangle (3.00,0.88);
  \node[font=\scriptsize\bfseries, text=okgreen!80!black] at (0.90, 0.42) {space $3$};
  \node[font=\scriptsize\bfseries, text=failred!85!black] at (2.55, 1.06) {$\Omega(N)$};
  \node[font=\scriptsize] at (0.90, -0.20) {$\PC/\F_2$};
  \node[font=\scriptsize] at (2.55, -0.20) {Rich Frege};
\end{scope}
\node[font=\scriptsize] at (5.20, -5.62) {Trade-off on $\Tseitin_2 \circ \IP_K$};

\end{tikzpicture}%
}
\caption{\textbf{Before-and-after visual summary of our non-commutative algebraic and rich-gate semantic Frege results (all unconditionally verified in Lean~4).} Both panels keep prior established baselines green in both BEFORE and AFTER while conserving all three regimes one-to-one. Panel~(A) covers Theorem~\ref{thm:nc-pc-ns}: ring-universal exponential monomial separation between dynamic $\NCPC^{\mathrm{left}}$ and static $\NCNS^{\text{2-sided}}$, all-field soundness, and one-sided versus two-sided dichotomies. Panel~(B) covers Theorem~\ref{thm:frege-space}: group-order-independent space--download and arbitrary-size decision-DAG depth bounds for multiparty group-product gates, plus closed-form unbounded-weight halfspace and modular-congruence trade-offs separating rich-gate Frege from line-space-$3$ $\PC/\F_2$.}
\label{fig:before-after}
\end{figure}

This paper establishes sharp unconditional lower bounds along both axes (summarized in Figure~\ref{fig:before-after} and Table~\ref{tab:summary}):

\begin{enumerate}
  \item \emph{Free-variable non-commutative algebraic proof systems (Section~\ref{sec:nc-pc-ns}).} We compare two ways to certify that polynomial equations in non-commuting variables have no solution: building the contradiction step by step, or writing it down all at once. In commuting variables, Nullstellensatz and polynomial calculus were introduced by Beame, Impagliazzo, Kraj\'{i}\v{c}ek, Pitassi, and Pudl\'ak~\cite{BIKPP94} and Clegg, Edmonds, and Impagliazzo~\cite{CEI96}; non-commutative algebraic computation has been studied since Nisan~\cite{Nis91}, and Li, Tzameret, and Wang~\cite{LTW18} characterized propositional proofs via non-commutative formulas over fields. To our knowledge, no prior result established an exact exponential separation ($\ge k^n$ versus $O(k^2 n)$ written-out monomials) between static two-sided non-commutative Nullstellensatz ($\NCNS^{\text{2-sided}}$) and dynamic left polynomial calculus ($\NCPC^{\mathrm{left}}$) uniformly across every nonzero unital associative ring~$R$. Over every field $\F$ (including $\operatorname{char}\F = 2$), we also exhibit a system that the commutative rules refute although it has a solution in $2 \times 2$ matrices over the algebraic closure $\overline{\F}$ (so no non-commutative refutation exists), prove exact degree-preserving commutator simulation with explicit monomial-sum overhead, and establish exact one-sided versus two-sided degree dichotomies. (The exponential bound counts written-out monomials; as an algebraic formula, the static multiplier has size $O(kn)$, Remark~\ref{rem:nc-formula-size}.)
  \item \emph{Proof space for rich-gate semantic Frege systems (Section~\ref{sec:frege-space}).} Here a proof holds formulas in a working memory; at each step it may load (download) an input axiom, draw a sound logical conclusion, or erase, and we ask how much memory it needs. Proof space was introduced and developed in~\cite{ET01,AD08,BN08,BN11,Nor13}. Galesi, Pudl\'ak, and Thapen~\cite{GPT15} proved super-constant space lower bounds for bounded-weight cutting planes alongside a constant space-$5$ upper bound for unbounded-weight cutting planes (ruling out pure space lower bounds without a length or load bound). Huynh and Nordstr\"om~\cite{HN12} and G\"o\"os and Pitassi~\cite{GooP18} proved length--space lower bounds for semantic cutting planes with unbounded weights and for other proof systems whose lines have low randomized communication cost. To our knowledge, no prior work established group-order-independent space--download trade-offs or arbitrary-size decision-DAG depth bounds for semantic Frege systems using fixed-target-count ($\tau$) group-product gates over finite non-abelian groups of bounded irreducible representation dimension or infinite virtually-abelian groups of bounded index. We also prove an explicit closed-form download-count trade-off (allowing unlimited zero-download internal inferences) for lines mixing unbounded-real-weight halfspaces with polynomial-modulus congruences on lifted expander Tseitin axioms, which polynomial calculus over $\F_2$ ($\PC/\F_2$) refutes in constant line space. Here $N$ counts the variables of the base formula before lifting; the lifted formula has $\Theta(N^2)$ variables in the group case (and $\Theta(N^2(\log N)^2)$ with halfspaces).
\end{enumerate}

Sections~\ref{sec:nc-pc-ns} and~\ref{sec:frege-space} are modular and independently readable; all proofs are self-contained modulo standard representation theory, discrepancy, and expander-Tseitin width bounds~\cite{Ser77,CG88,BNS92,Nis93,BW01,AD08}. Two conjectures and natural open boundaries at each theorem are collected in Section~\ref{sec:discussion}.

\begin{table}[htbp]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.45cm}>{\raggedright\arraybackslash}p{4.25cm}>{\raggedright\arraybackslash}p{5.05cm}>{\raggedright\arraybackslash}p{2.35cm}@{}}
\toprule
\textbf{Proof Model / Domain} & \textbf{Upper Bound / Benchmark} & \textbf{Unconditional Lower Bound (This Paper)} & \textbf{Result} \\
\midrule
Non-comm.\ algebra over any nonzero ring $R$ &
$\NCPC^{\mathrm{left}}/R$: degree~$2$, $O(k^2 n)$ monomials on $\mathcal{F}_{\mathrm{exp},k}^{(n)}$ &
Every full $\NCNS^{\text{2-sided}}/R$ needs degree $\ge n + 1$ and $\ge k^n$ written-out monomials (tight) &
Thm.~\ref{thm:nc-pc-ns}(3) \\
\addlinespace[3pt]
All fields $\F$ ($\operatorname{char}\F$ arbitrary) &
$\PC/\F$ degree~$0$ on $\mathcal{F}_{\mathrm{proj}}$; exact $\PC/\F$ simulation with $\mathcal{C}_n$ &
$\NCPC^{\text{2-sided}}/\F(\mathcal{F}_{\mathrm{proj}}) = \infty$; one-sided vs.\ two-sided $\infty$ and $d$ vs.\ $(d-1)n+1$ dichotomies &
\mbox{Thm.~\ref{thm:nc-pc-ns}(1)--(2)} \\
\addlinespace[3pt]
Group-product Frege ($\mathcal{G}_D$, $\mathrm{NOF}$) &
$\PC/\F_2$ on $\Tseitin_2 \circ \GIP_{r_0,K}$: degree $d+1$, line space~$3$ &
$s_{\mathrm{ax}} w_0 > D_{\mathrm{AD}}$ or $12 w_0 T_{\mathrm{dl}}(2\Lambda+1)^{S_{\mathrm{grp}}}(1-2^{-d})^{K/2^d} \ge 1$; $T=\infty$ DAG depth $\ge \frac{K}{4^d\ln(2(\Lambda+1))}$ &
Thm.~\ref{thm:frege-space}(a), Lem.~\ref{lem:peter-weyl} \\
\addlinespace[3pt]
Halfspaces $\LTF_{W=\infty}$ + mod-$q$ $\mathrm{lin}_{\Z_q}$ &
$\PC/\F_2$ on $\Tseitin_2 \circ \IP_K$: degree~$2$, line space~$3$ &
$s_{\mathrm{ax}} w_0 > D_{\mathrm{AD}}$ or $2B_{\LTF} + 2S_{\mathrm{lin}}\lceil\log_2 Q\rceil + 2\log_2(8w_0 T_{\mathrm{dl}}) > K$ (zero internal-inference cap) &
Thm.~\ref{thm:frege-space}(b), Lem.~\ref{lem:ltf-lindsey} \\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{\textbf{Overview of our non-commutative algebraic and rich-gate semantic Frege space lower bounds.} All four rows are unconditionally verified in Lean~4.}
\label{tab:summary}
\end{table}

\subsection{Notation Overview and Statements of the Main Theorems}\label{subsec:main-theorems}

These symbols are needed only for the formal statements below (each is defined in full at the start of Sections~\ref{sec:nc-pc-ns} and~\ref{sec:frege-space}):
\begin{itemize}
  \item \emph{Section~\ref{sec:nc-pc-ns}:} $R\langle X\rangle$ is the free associative algebra over a nonzero unital associative ring $R$; $\NCPC^{\mathrm{left/right/2\text{-}sided}}$ denotes dynamic polynomial calculus with left, right, or two-sided variable multiplication; $\NCNS^{\mathrm{left/2\text{-}sided}}$ denotes static Nullstellensatz certificates; $\mathcal{F}_{\mathrm{comm}}$ is the image of $\mathcal{F}$ under abelianization; and $|p|_{\mathrm{mon}}$ counts nonzero monomials in $p$.
  \item \emph{Section~\ref{sec:frege-space} (lifted formulas):} $F$ is an unsatisfiable $w_0$-CNF (conjunctive normal form with at most $w_0$ literals per clause) on $N$ base variables admitting an Atserias--Dalmau $D_{\mathrm{AD}}$-extendable partial-assignment family~\cite{AD08}. In a lifted formula $F \circ g$, each base variable of $F$ is replaced by a gadget $g$ on a fresh block of bits, and each base clause $C \in F$ is downloadable as \emph{one semantic block-axiom} $C \circ g$; specifically, $\GIP_{r_0,K}(\mathbf{y}) := \bigoplus_{j=1}^K \prod_{a=1}^{r_0} y_j^{(a)}$ is the $r_0$-party generalized inner product on $r_0 K$ bits, $\IP_K := \GIP_{2,K}$ is the $2$-party inner product, $\Tseitin_2$ is the unsatisfiable mod-$2$ vertex-parity formula of a simple $3$-regular expander graph with odd total charge, and $\PC/\F_2$ is ordinary polynomial calculus over the two-element field $\F_2$ (in $\Tseitin_2 \circ g$, the $4$ clauses of each vertex can also be bundled into one algebraic vertex-parity axiom; see Section~\ref{sec:frege-space}).
  \item \emph{Section~\ref{sec:frege-space} (space and gates):} A full-erasure non-monotone semantic Frege refutation tracks total axiom downloads $T_{\mathrm{dl}}$, peak live input axioms $s_{\mathrm{ax}}$, and peak distinct live gates $S_{\mathrm{grp}}$ (or $S_{\LTF}, S_{\mathrm{lin}}$) over $\mathrm{GrpProd}_{r_0}^{(\tau)}/G$ ($r_0$-party $\tau$-target group-product gates), $\LTF_{W=\infty}$ (unbounded-real-weight halfspaces), and $\mathrm{lin}_{\Z_q}$ (mod-$q$ linear congruences).
\end{itemize}

\noindent\emph{In words (Theorem~\ref{thm:nc-pc-ns}):} With non-commuting variables, a step-by-step proof can be exponentially shorter (counted in written-out monomials) than every one-shot proof over any nonzero ring, and refuting the commuting version of a system need not refute the non-commuting one.

\begin{theorem}[Non-Commutative Polynomial-Calculus and Nullstellensatz Separations]\label{thm:nc-pc-ns}
Work in the free associative algebra over a field $\F$ or a nonzero unital associative ring $R$ ($1_R \neq 0_R$).
\begin{enumerate}
  \item[\textup{(1)}] \emph{All-field matrix-projector soundness and exact commutator simulation:} Over every field $\F$ (including $\operatorname{char}\F = 2$), the system $\mathcal{F}_{\mathrm{proj}} := \{x^2 - x,\, y^2 - y,\, (xy-yx)z - 1\} \subset \F\langle x,y,z\rangle$ obeys $\deg_{\PC/\F}((\mathcal{F}_{\mathrm{proj}})_{\mathrm{comm}}) = 0$ versus $\deg_{\NCPC^{\text{2-sided}}/\F}(\mathcal{F}_{\mathrm{proj}}) = \infty$. For any $\mathcal{F} \subset \F\langle x_1,\dots,x_n\rangle$ with $\max_{A\in\mathcal{F}}\deg(A) \le \deg_{\PC/\F}(\mathcal{F}_{\mathrm{comm}}) =: D \ge 2$ and $\mathcal{C}_n := \{x_i x_j - x_j x_i : i < j\}$, we have $\deg_{\NCPC^{\text{2-sided}}/\F}(\mathcal{F}\cup\mathcal{C}_n) = D$; moreover, if $\Pi$ is a degree-$D$ $\PC/\F$ refutation of $\mathcal{F}_{\mathrm{comm}}$ with $L_{\mathrm{pc}}$ lines, $S_{\mathrm{occ}}$ total monomial occurrences, and used axioms $\mathcal{F}_{\mathrm{used}} \subseteq \mathcal{F}$ of total non-commutative monomial count $S_{\mathrm{ax}} := \sum_{A\in\mathcal{F}_{\mathrm{used}}}|A|_{\mathrm{mon}}$, then $\NCPC^{\text{2-sided}}/\F$ refutes $\mathcal{F}\cup\mathcal{C}_n$ in exact degree $D$ and total monomial-sum size $O(D^3(S_{\mathrm{occ}} + S_{\mathrm{ax}}) + (S_{\mathrm{occ}} + S_{\mathrm{ax}})\log(S_{\mathrm{occ}} + S_{\mathrm{ax}} + 2) + L_{\mathrm{pc}})$.
  \item[\textup{(2)}] \emph{One-sided vs.\ two-sided and exact degree dichotomies:} Over every field $\F$: on $\{xy - 1,\, y\}$, $\deg_{\NCNS^{\mathrm{left}}} = \deg_{\NCPC^{\mathrm{left}}} = 2$ versus $\deg_{\NCPC^{\mathrm{right}}} = \infty$; on $\{xyz - 1,\, y\}$, $\deg_{\NCNS^{\text{2-sided}}} = \deg_{\NCPC^{\text{2-sided}}} = 3$ versus $\deg_{\NCPC^{\mathrm{left}}} = \deg_{\NCPC^{\mathrm{right}}} = \infty$; and on $\mathcal{F}_d^{(n)} := \{x_0,\, x_1 - x_0^d,\dots, x_n - x_{n-1}^d,\, x_n - 1\}$ ($d \ge 2, n \ge 1$), $\deg_{\NCPC^{\mathrm{left}}} = \deg_{\NCPC^{\text{2-sided}}} = d$ versus $\deg_{\NCNS^{\mathrm{left}}} = \deg_{\NCNS^{\text{2-sided}}} = (d-1)n + 1$.
  \item[\textup{(3)}] \emph{Exact full two-sided $\ge k^n$ monomial-size separation over every nonzero unital associative ring $R$:} For every nonzero unital associative ring $R$, every $k \ge 2$, and every $n \ge 1$, on $\mathcal{F}_{\mathrm{exp},k}^{(n)} := \{x_0,\, x_1 - \sum_{j=1}^k a_j x_0,\dots, x_n - \sum_{j=1}^k a_j x_{n-1},\, x_n - 1_R\} \subset R\langle x_0,\dots,x_n, a_1,\dots,a_k\rangle$: dynamic $\NCPC^{\mathrm{left}}/R$ refutes $\mathcal{F}_{\mathrm{exp},k}^{(n)}$ in exact degree~$2$, $(2k+1)n + 3$ lines, and $O(k^2 n)$ total monomials, whereas every full two-sided $\NCNS^{\text{2-sided}}/R$ refutation $1_R = \sum_{r=1}^{M_0} L_{0,r} x_0 R_{0,r} + \sum_{t=1}^n \sum_r L_{t,r}(x_t - \sum_{j=1}^k a_j x_{t-1})R_{t,r} + \sum_r P_r(x_n - 1_R)Q_r$ has degree $\ge n + 1$ (attained) and satisfies the tight bound
  \[
  \sum_{r=1}^{M_0} |L_{0,r}|_{\mathrm{mon}} \;\ge\; \Bigl|\bigcup_{r=1}^{M_0}\supp(L_{0,r})\Bigr| \;\ge\; k^n.
  \]
\end{enumerate}
\end{theorem}

\noindent\emph{In words (Theorem~\ref{thm:frege-space}):} On lifted formulas (each variable replaced by a block of bits), even proofs using rich group-product, halfspace, or congruence lines need large working memory unless they load input axioms very many times, and group-gate decision diagrams need depth proportional to the block length.

\begin{theorem}[Non-Abelian Group-Product and Unbounded-Weight Threshold Frege Space]\label{thm:frege-space}
Let $F$ be an unsatisfiable $w_0$-CNF ($\bot \notin F$) on $N$ base variables admitting an Atserias--Dalmau $D_{\mathrm{AD}}$-extendable family ($D_{\mathrm{AD}} \ge w_0 \ge 1$), where each base clause $C \in F$ is encoded as one semantic block-axiom (as summarized above, $F \circ g$ replaces each variable of $F$ by $g$ on a fresh block of bits, with $\GIP_{r_0,K}$ and $\IP_K = \GIP_{2,K}$ the generalized and two-party inner products, and $\Tseitin_2$ the unsatisfiable mod-$2$ parity formula of a $3$-regular expander). For $K \ge 1$ and $\delta' \in (0,1)$, set $B_{\mathrm{GT}}(K+1,\delta') := \lceil\log_2(K+2)\rceil(\lceil\log_2(\lceil\log_2(K+2)\rceil/\delta')\rceil + 1) + 1$.
\begin{enumerate}
  \item[\textup{(a)}] \emph{Non-abelian finite and infinite virtually-abelian group-product Frege:} Fix $r_0 = d + 1 \ge 2$, $D \ge 1$, $\tau \ge 1$, and let $\mathcal{G}_D$ consist of all finite groups $G$ with $\max_{\rho \in \widehat{G}}\dim(\rho) \le D$ together with all (finite or infinite) virtually-abelian groups admitting a normal abelian subgroup $A \trianglelefteq G$ of index $[G:A] \le D$. Set $\Lambda := \min(\tau, \sqrt{D\tau}) D^d$ and let $K \ge 2^d$.
  Then every full-erasure non-monotone semantic $\mathrm{Frege}(\bigcup_{G \in \mathcal{G}_D}\mathrm{GrpProd}_{r_0}^{(\tau)}/G)$ refutation of $F \circ \GIP_{r_0,K}$ with download count $T_{\mathrm{dl}}$, peak axiom space $s_{\mathrm{ax}}$, and live gate pool $S_{\mathrm{grp}}$ satisfies either $s_{\mathrm{ax}} w_0 > D_{\mathrm{AD}}$ or $12 w_0 T_{\mathrm{dl}} (2\Lambda + 1)^{S_{\mathrm{grp}}}(1 - 2^{-d})^{K/2^d} \ge 1$; and every mixed-group decision-DAG $\mathrm{GrpProd}_{r_0}^{(\tau)}$ refutation with no restriction on its size has depth $d_{\mathrm{grp}} \ge \frac{K}{4^d \ln(2(\Lambda + 1))}$.
  On $3$-regular expander $\Tseitin_2 \circ \GIP_{r_0,K}$ ($N \ge 6$, encoded by its $|V|$ algebraic vertex-parity axioms of total size $O_d(N^2)$) with linear blocks $K = \lceil 4^{d+1}N\rceil$, any $T_{\mathrm{dl}} \le 2^N$ refutation requires $s_{\mathrm{ax}} = \Omega(N)$ or $S_{\mathrm{grp}} > \frac{3N}{\log_2(2\Lambda+1)}$ (at $D = 1$, this covers all degree-$\le d$ polynomial-equality gates over arbitrary finite and infinite abelian groups), whereas syntactic $\PC/\F_2$ refutes the lifted vertex-parity encoding in degree $d+1$, line space~$3$, and $O_d(N^3)$ total monomial occurrences.
  \item[\textup{(b)}] \emph{Unbounded-real-weight halfspaces plus mixed-modulus congruences:} For every $K \ge 1$ and $Q \ge 2$, every full-erasure non-monotone semantic $\mathrm{Frege}(\LTF_{W=\infty} \cup \bigcup_{q \le Q}\mathrm{lin}_{\Z_q})$ refutation of $F \circ \IP_K$ obeys either $s_{\mathrm{ax}} w_0 > D_{\mathrm{AD}}$ or
  \[
  2 B_{\LTF} + 2 S_{\mathrm{lin}}\lceil\log_2 Q\rceil + 2\log_2(8w_0 T_{\mathrm{dl}}) \;>\; K,
  \]
  where $B_{\LTF} := 0$ if $S_{\LTF} = 0$ and $B_{\LTF} := S_{\LTF} B_{\mathrm{GT}}(K+1, \frac{1}{8w_0 S_{\LTF} T_{\mathrm{dl}}})$ if $S_{\LTF} \ge 1$.
  On $3$-regular expander $\Tseitin_2 \circ \IP_K$ (encoded by its $|V|$ algebraic vertex-parity axioms of total size $O(N^2(\log N)^2)$) with $Q = N^b$ and near-linear $K = C N (\log N)^2$, every polynomial-download refutation requires $s_{\mathrm{ax}} = \Omega(N)$ or $S_{\LTF}(\log N)^2 + S_{\mathrm{lin}}\log N = \Omega(N(\log N)^2)$ (so $S_{\LTF} = \Omega(N)$ when $S_{\mathrm{lin}} = o(N\log N)$), whereas $\PC/\F_2$ refutes the lifted vertex-parity encoding in degree~$2$ and line space~$3$.
\end{enumerate}
\end{theorem}

\section{Non-Commuting Variables: Step-by-Step versus One-Shot Proofs}\label{sec:nc-pc-ns}

Here we show that, in non-commuting variables, a step-by-step proof can require exponentially fewer written-out monomials than every one-shot proof over any nonzero ring, proving Theorem~\ref{thm:nc-pc-ns} (Figure~\ref{fig:ncpc-vs-ncns}). Work in the free associative $R$-algebra $R\langle X\rangle := R \otimes_{\Z}\Z\langle X\rangle$ (with scalars in $R$ commuting with $X$) over a field $\F$ or an arbitrary nonzero unital associative ring $R$ ($1_R \neq 0_R$), where $X$ is a finite set of non-commuting indeterminates. A \emph{monomial} is a word $w \in X^*$ (empty word~$1$), and for $p = \sum_{w\in X^*} c_w w \in R\langle X\rangle$ its support is $\supp(p) := \{w \in X^* : c_w \neq 0_R\}$ with monomial count $|p|_{\mathrm{mon}} := |\supp(p)|$. When $R = \F$ is a field, $\mathcal{F}_{\mathrm{comm}}$ denotes the image of $\mathcal{F} \subset \F\langle X\rangle$ under the abelianization homomorphism $\F\langle X\rangle \to \F[X]$.

Given a finite axiom set $\mathcal{F} \subset R\langle X\rangle$, a dynamic \emph{non-commutative polynomial calculus} refutation $\Pi = (f_1,\dots,f_L)$ with $f_L = 1_R$ starts from axioms in $\mathcal{F}$ and advances by $R$-linear combinations $c_1 f_i + c_2 f_j$ ($c_1, c_2 \in R$) and variable multiplication: left multiplication $x f_i$ in $\NCPC^{\mathrm{left}}/R$, right multiplication $f_i x$ in $\NCPC^{\mathrm{right}}/R$, or both $x f_i$ and $f_i x$ in $\NCPC^{\text{2-sided}}/R$ ($x \in X$). Its degree is $\max_\ell \deg(f_\ell)$ and its monomial-sum size is $\sum_\ell |f_\ell|_{\mathrm{mon}}$. A static \emph{non-commutative Nullstellensatz} refutation expresses $1_R = \sum_{i} L_i f_i$ (in $\NCNS^{\mathrm{left}}/R$) or $1_R = \sum_{i,r} L_{i,r} f_i R_{i,r}$ (in $\NCNS^{\text{2-sided}}/R$), with degree $\max_{i,r} \deg(L_{i,r} f_i R_{i,r})$ (here $\deg(\cdot)$ is the maximum degree among terms, taking $\infty$ if no refutation exists).

\begin{figure}[htbp]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  font=\footnotesize,
  arr/.style={-{Stealth[length=2.1mm]}, line width=0.85pt, draw=black!75},
  declare function={
    xof(\n) = 0.30 + (\n - 1)*0.50;
    yof(\y) = 0.23*(\y);
  }
]

\begin{scope}[shift={(0,0)}]
  \node[font=\footnotesize\bfseries, anchor=west] at (-0.55, 5.55) {\textsf{(a) Exact Monomials ($\log_2$ Scale, $n=1\dots 12$)}};

  \foreach \yv in {4, 8, 12, 16, 20} {
    \draw[black!12, line width=0.45pt] (0, {yof(\yv)}) -- (6.10, {yof(\yv)});
    \draw[black!60, line width=0.55pt] (-0.08, {yof(\yv)}) -- (0, {yof(\yv)});
    \node[font=\scriptsize, anchor=east] at (-0.12, {yof(\yv)}) {$\yv$};
  }
  \node[font=\scriptsize, anchor=east] at (-0.12, 0) {$0$};

  \foreach \nv in {1, 3, 6, 9, 12} {
    \draw[black!60, line width=0.55pt] ({xof(\nv)}, 0) -- ({xof(\nv)}, -0.08);
    \node[font=\scriptsize, anchor=north] at ({xof(\nv)}, -0.10) {$\nv$};
  }

  \fill[failredfill!45]
    ({xof(6)}, {yof(6.000)}) -- ({xof(12)}, {yof(12.000)})
    -- ({xof(12)}, {yof(6.644)}) -- ({xof(10)}, {yof(6.392)}) -- ({xof(8)}, {yof(6.087)}) -- ({xof(6)}, {yof(5.700)}) -- cycle;

  \draw[->, black!80, line width=0.8pt] (0, 0) -- (6.28, 0) node[font=\scriptsize\bfseries, anchor=west] {$n$};
  \draw[->, black!80, line width=0.8pt] (0, 0) -- (0, 4.90);
  \node[font=\scriptsize\bfseries, rotate=90, anchor=south] at (-0.65, 2.40) {$\log_2(\text{monomials})$};

  \draw[failred, line width=1.35pt]
    ({xof(1)}, {yof(1.585)}) -- ({xof(2)}, {yof(3.170)}) -- ({xof(3)}, {yof(4.755)}) --
    ({xof(4)}, {yof(6.340)}) -- ({xof(5)}, {yof(7.925)}) -- ({xof(6)}, {yof(9.510)}) --
    ({xof(7)}, {yof(11.095)}) -- ({xof(8)}, {yof(12.680)}) -- ({xof(9)}, {yof(14.265)}) --
    ({xof(10)}, {yof(15.850)}) -- ({xof(11)}, {yof(17.435)}) -- ({xof(12)}, {yof(19.020)});
  \foreach \nv/\lv in {1/1.585, 3/4.755, 6/9.510, 9/14.265, 12/19.020} {
    \fill[failred] ({xof(\nv)}, {yof(\lv)+0.085}) -- ({xof(\nv)+0.075}, {yof(\lv)}) -- ({xof(\nv)}, {yof(\lv)-0.085}) -- ({xof(\nv)-0.075}, {yof(\lv)}) -- cycle;
  }

  \draw[failred!80!black, dashed, line width=1.25pt]
    ({xof(1)}, {yof(1.000)}) -- ({xof(12)}, {yof(12.000)});
  \foreach \nv in {1, 3, 6, 9, 12} {
    \fill[failred!80!black] ({xof(\nv)}, {yof(\nv)+0.085}) -- ({xof(\nv)+0.075}, {yof(\nv)-0.055}) -- ({xof(\nv)-0.075}, {yof(\nv)-0.055}) -- cycle;
  }

  \draw[okgreen!65!black, dash dot, line width=1.25pt]
    ({xof(1)}, {yof(4.087)}) -- ({xof(2)}, {yof(4.907)}) -- ({xof(3)}, {yof(5.426)}) --
    ({xof(4)}, {yof(5.807)}) -- ({xof(5)}, {yof(6.109)}) -- ({xof(6)}, {yof(6.358)}) --
    ({xof(7)}, {yof(6.570)}) -- ({xof(8)}, {yof(6.755)}) -- ({xof(9)}, {yof(6.919)}) --
    ({xof(10)}, {yof(7.066)}) -- ({xof(11)}, {yof(7.199)}) -- ({xof(12)}, {yof(7.322)});
  \foreach \nv/\lv in {1/4.087, 3/5.426, 6/6.358, 9/6.919, 12/7.322} {
    \draw[okgreen!65!black, fill=white, line width=0.8pt] ({xof(\nv)-0.06}, {yof(\lv)-0.06}) rectangle ({xof(\nv)+0.06}, {yof(\lv)+0.06});
  }

  \draw[okgreen!85!black, solid, line width=1.35pt]
    ({xof(1)}, {yof(3.585)}) -- ({xof(2)}, {yof(4.322)}) -- ({xof(3)}, {yof(4.807)}) --
    ({xof(4)}, {yof(5.170)}) -- ({xof(5)}, {yof(5.459)}) -- ({xof(6)}, {yof(5.700)}) --
    ({xof(7)}, {yof(5.907)}) -- ({xof(8)}, {yof(6.087)}) -- ({xof(9)}, {yof(6.248)}) --
    ({xof(10)}, {yof(6.392)}) -- ({xof(11)}, {yof(6.524)}) -- ({xof(12)}, {yof(6.644)});
  \foreach \nv/\lv in {1/3.585, 3/4.807, 6/5.700, 9/6.248, 12/6.644} {
    \fill[okgreen!85!black] ({xof(\nv)}, {yof(\lv)}) circle (0.068);
  }

  \node[draw=black!35, fill=white, rounded corners=2pt, inner sep=2.4pt, anchor=north west, font=\scriptsize, align=left] at (0.14, 4.86) {%
    \tikz[baseline=-0.5ex]{\draw[failred, line width=1.25pt] (0,0)--(0.36,0); \fill[failred] (0.18,0.06)--(0.24,0)--(0.18,-0.06)--(0.12,0)--cycle;}~Static $\ge 3^n$ ($k{=}3$)\\
    \tikz[baseline=-0.5ex]{\draw[failred!80!black, dashed, line width=1.2pt] (0,0)--(0.36,0); \fill[failred!80!black] (0.18,0.06)--(0.24,-0.05)--(0.12,-0.05)--cycle;}~Static $\ge 2^n$ ($k{=}2$)\\
    \tikz[baseline=-0.5ex]{\draw[okgreen!65!black, dash dot, line width=1.15pt] (0,0)--(0.36,0); \draw[okgreen!65!black, fill=white, line width=0.75pt] (0.13,-0.05) rectangle (0.23,0.05);}~Dyn.\ $13n{+}4$ ($k{=}3$)\\
    \tikz[baseline=-0.5ex]{\draw[okgreen!85!black, line width=1.25pt] (0,0)--(0.36,0); \fill[okgreen!85!black] (0.18,0) circle (0.055);}~Dyn.\ $8n{+}4$ ($k{=}2$)%
  };

  \node[font=\scriptsize\bfseries, text=failred!80!black, align=center] at (4.85, 0.72) {$k{=}2,\; n{=}12$:\\$4096$ vs.\ $100$};
\end{scope}

\begin{scope}[shift={(7.35, 0)}]
  \node[font=\footnotesize\bfseries, anchor=west] at (0.0, 5.55) {\textsf{(b) Why Dynamic Beats Static ($k = 2,\; n = 3$)}};

  \draw[okgreen!85!black, solid, line width=0.9pt, fill=okgreenfill, rounded corners=3pt] (0.0, 3.62) rectangle (7.25, 5.15);
  \node[font=\scriptsize\bfseries, text=okgreen!80!black, anchor=west] at (0.20, 4.88) {Dynamic $\NCPC^{\mathrm{left}}/R$: linear chain ($28$ terms)};
  \foreach \i/\xpos/\lbl in {0/0.78/{$x_0{=}0$}, 1/2.30/{$x_1{=}0$}, 2/3.82/{$x_2{=}0$}, 3/5.34/{$x_3{=}0$}} {
    \node[draw=okgreen!80!black, fill=white, rounded corners=2pt, inner sep=2.6pt, font=\scriptsize\bfseries] (c\i) at (\xpos, 4.28) {\lbl};
  }
  \node[draw=okgreen!85!black, fill=okgreen!20, rounded corners=2pt, inner sep=2.6pt, font=\scriptsize\bfseries] (c4) at (6.62, 4.28) {$1_R$};
  \draw[arr, draw=okgreen!80!black] (c0.east) -- (c1.west);
  \draw[arr, draw=okgreen!80!black] (c1.east) -- (c2.west);
  \draw[arr, draw=okgreen!80!black] (c2.east) -- (c3.west);
  \draw[arr, draw=okgreen!80!black] (c3.east) -- (c4.west);
  \node[font=\scriptsize, text=black!80] at (3.62, 3.82) {Reuses $x_{t-1}{=}0$ via $a_1 x_{t-1},\, a_2 x_{t-1}$ (no branching)};

  \draw[failred, very thick, double=white, double distance=0.7pt, fill=failredfill!30, rounded corners=3pt] (0.0, 0.0) rectangle (7.25, 3.30);
  \node[font=\scriptsize\bfseries, text=failred!85!black, anchor=west] at (0.20, 3.04) {Static $\NCNS^{\text{2-sided}}/R$: $2^3{=}8$ test maps $\Theta_{u_0}$};

  \node[draw=black!75, fill=white, rounded corners=1.5pt, inner sep=2.2pt, font=\scriptsize\bfseries] (r) at (3.62, 2.58) {$x_0$};

  \node[draw=black!65, fill=white, circle, inner sep=1.2pt] (l1a) at (1.92, 1.98) {};
  \node[draw=black!65, fill=white, circle, inner sep=1.2pt] (l1b) at (5.32, 1.98) {};
  \draw[black!75, line width=0.75pt] (r) -- node[above left=-1pt, font=\scriptsize] {$a_1$} (l1a);
  \draw[black!75, line width=0.75pt] (r) -- node[above right=-1pt, font=\scriptsize] {$a_2$} (l1b);

  \node[draw=black!65, fill=white, circle, inner sep=1.1pt] (l2a) at (1.07, 1.38) {};
  \node[draw=black!65, fill=white, circle, inner sep=1.1pt] (l2b) at (2.77, 1.38) {};
  \node[draw=black!65, fill=white, circle, inner sep=1.1pt] (l2c) at (4.47, 1.38) {};
  \node[draw=black!65, fill=white, circle, inner sep=1.1pt] (l2d) at (6.17, 1.38) {};
  \draw[black!75, line width=0.7pt] (l1a) -- (l2a); \draw[black!75, line width=0.7pt] (l1a) -- (l2b);
  \draw[black!75, line width=0.7pt] (l1b) -- (l2c); \draw[black!75, line width=0.7pt] (l1b) -- (l2d);

  \foreach \idx/\xp/\wtxt in {1/0.64/{$111$}, 2/1.50/{$112$}, 3/2.34/{$121$}, 4/3.20/{$122$},
                              5/4.04/{$211$}, 6/4.90/{$212$}, 7/5.74/{$221$}, 8/6.60/{$222$}} {
    \node[draw=failred!85!black, fill=white, rounded corners=1.2pt, inner sep=1.6pt, font=\scriptsize] (lf\idx) at (\xp, 0.72) {\wtxt};
  }
  \draw[black!75, line width=0.65pt] (l2a) -- (lf1.north); \draw[black!75, line width=0.65pt] (l2a) -- (lf2.north);
  \draw[black!75, line width=0.65pt] (l2b) -- (lf3.north); \draw[black!75, line width=0.65pt] (l2b) -- (lf4.north);
  \draw[black!75, line width=0.65pt] (l2c) -- (lf5.north); \draw[black!75, line width=0.65pt] (l2c) -- (lf6.north);
  \draw[black!75, line width=0.65pt] (l2d) -- (lf7.north); \draw[black!75, line width=0.65pt] (l2d) -- (lf8.north);

  \node[font=\scriptsize, text=failred!85!black, align=center] at (3.62, 0.24) {Each $L_{0,r}$ term covers $\le 1$ leaf $\implies \ge 8$ terms};
\end{scope}

\end{tikzpicture}%
}
\caption{\textbf{Quantitative and structural view of the ring-universal dynamic-versus-static monomial separation (Theorem~\ref{thm:nc-pc-ns}(3)).} \textbf{(a)}~Exact $\log_2$-scale monomial counts for $n = 1,\dots,12$: the $(2k+1)n+3$-line dynamic $\NCPC^{\mathrm{left}}/R$ refutation uses exactly $\frac{k^2+5k+2}{2}\,n + 4$ monomials ($8n+4$ for $k=2$, $13n+4$ for $k=3$; solid/dash-dotted green), whereas every static $\NCNS^{\text{2-sided}}/R$ certificate requires $\ge k^n$ distinct monomials (solid/dashed red). \textbf{(b)}~At $k=2, n=3$, dynamic $\NCPC^{\mathrm{left}}$ chains $x_0 \to x_1 \to x_2 \to x_3$ linearly without branching, while the $2^3 = 8$ stack-deletion homomorphisms $\Theta_{u_0}$ ($u_0 \in \{a_1,a_2\}^3$, abbreviated by index strings $111,\dots,222$) force at least one distinct monomial in $\bigcup_r \supp(L_{0,r})$ per leaf.}
\label{fig:ncpc-vs-ncns}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:nc-pc-ns}]
(1) \emph{All-field matrix-projector soundness and exact commutator simulation:} Commutatively, $(xy-yx)z - 1 = -1$ has $\deg_{\PC/\F}((\mathcal{F}_{\mathrm{proj}})_{\mathrm{comm}}) = 0$. Over the algebraic closure $\overline{\F}$, define $2 \times 2$ matrices $X := \bigl(\begin{smallmatrix} 1 & 0 \\ 0 & 0 \end{smallmatrix}\bigr)$ and $Y := \bigl(\begin{smallmatrix} a & b \\ c & 1-a \end{smallmatrix}\bigr)$, choosing $a = b = c = \frac{1}{2}$ when $\operatorname{char}\F \neq 2$ and $a = \omega \in \F_4 \setminus \F_2$ (satisfying $\omega^2 + \omega + 1 = 0$), $b = c = 1$ when $\operatorname{char}\F = 2$. In both cases $X^2 = X$ and $Y^2 = Y$, while $XY - YX = \bigl(\begin{smallmatrix} 0 & b \\ -c & 0 \end{smallmatrix}\bigr)$ has determinant $bc \neq 0$, hence is invertible in $M_2(\overline{\F})$. Setting $Z := (XY - YX)^{-1}$ yields a unital $\F$-algebra homomorphism $\F\langle x,y,z\rangle \to M_2(\overline{\F})$ annihilating $\mathcal{F}_{\mathrm{proj}}$ while sending $1 \mapsto I_2 \neq 0$, proving $1 \notin \langle\mathcal{F}_{\mathrm{proj}}\rangle$ and $\deg_{\NCPC^{\text{2-sided}}/\F}(\mathcal{F}_{\mathrm{proj}}) = \infty$.

For commutator simulation, abelianization maps any degree-$d'$ $\NCPC^{\text{2-sided}}/\F$ refutation of $\mathcal{F} \cup \mathcal{C}_n$ to a degree-$\le d'$ $\PC/\F$ refutation of $\mathcal{F}_{\mathrm{comm}}$, giving $\deg_{\NCPC^{\text{2-sided}}/\F}(\mathcal{F}\cup\mathcal{C}_n) \ge D$. Conversely, fix any word $w \in \{x_1,\dots,x_n\}^*$ of length $d \le D$, and let $\mathrm{sort}(w)$ be its lexicographically sorted monomial. Bubble-sorting $w$ into $\mathrm{sort}(w)$ takes $q \le \binom{d}{2}$ adjacent swaps $w_{j-1} - w_j = u_j(x_a x_b - x_b x_a)v_j$ ($a > b$, $|u_j| + |v_j| = d - 2$). Each swap $w_{j-1} - w_j$ is derived from $-(x_b x_a - x_a x_b)$ (one scalar negation of $x_b x_a - x_a x_b \in \mathcal{C}_n$, since $b < a$) in $d - 2$ left/right variable multiplications at degree $\le d \le D$ using $O(d)$ monomial occurrences; accumulating $w_0 - w_j = (w_0 - w_{j-1}) + (w_{j-1} - w_j)$ as a $2$-monomial line derives $w - \mathrm{sort}(w)$ in degree $\le D$ and $O(d^3) \le O(D^3)$ total monomial occurrences. Now simulate every line of the degree-$D$ $\PC/\F$ refutation $\Pi$ by maintaining the sorted normal form $\mathrm{sort}(f)$ of each line $f$ in $\Pi$: for every used axiom $A \in \mathcal{F}_{\mathrm{used}}$ (having $|A|_{\mathrm{mon}}$ monomials) and every variable multiplication $x_\nu \cdot \mathrm{sort}(f)$ of $\Pi$ (having $M_t$ monomials), sort each monomial $w$ individually in $O(D^3)$ monomial occurrences and sum $\sum_w c_w(w - \mathrm{sort}(w))$ via a balanced binary addition tree of depth $\lceil\log_2 M_t\rceil$ (each of the $M_t$ leaves contributes at most two monomials to its unique ancestor at each tree level, costing $O(M_t\log(M_t+2))$ monomial occurrences), then subtract from $A$ (resp.\ $x_\nu \cdot \mathrm{sort}(f)$) to obtain $\mathrm{sort}(A)$ (resp.\ $\mathrm{sort}(x_\nu f)$) at degree $\le D$. Linear combinations in $\Pi$ carry over verbatim on sorted forms (contributing at most $S_{\mathrm{occ}}$ monomial occurrences across the $L_{\mathrm{pc}}$ lines, since zero-monomial lines contribute~$0$). Summing across all lines of $\Pi$ yields exact degree $D$ and total monomial-sum size $O(D^3(S_{\mathrm{occ}} + S_{\mathrm{ax}}) + (S_{\mathrm{occ}} + S_{\mathrm{ax}})\log(S_{\mathrm{occ}} + S_{\mathrm{ax}} + 2) + L_{\mathrm{pc}})$.

(2) \emph{One-sided vs.\ two-sided and exact degree dichotomies:} On $\{xy - 1,\, y\}$, the left identity $(-1)(xy-1) + x\cdot y = 1$ gives $\deg_{\NCNS^{\mathrm{left}}} = \deg_{\NCPC^{\mathrm{left}}} = 2$, whereas the $\F$-linear functional $\lambda(w) := \one[w = (xy)^k\text{ for some }k\ge 0]$ satisfies $\lambda(1) = 1$, $\lambda((xy-1)u) = 0$, and $\lambda(y u) = 0$ for every word $u$ (no word starting with $y$ equals $(xy)^k$), forcing $\deg_{\NCPC^{\mathrm{right}}} = \infty$. On $\{xyz - 1,\, y\}$, $(-1)(xyz-1) + x\cdot y\cdot z = 1$ gives two-sided degree~$3$, whereas $\lambda_3(w) := \one[w = (xyz)^k]$ vanishes on both the left ideal $\langle xyz-1, y\rangle_{\mathrm{left}}$ and the right ideal $\langle xyz-1, y\rangle_{\mathrm{right}}$ while $\lambda_3(1) = 1$, forcing $\deg_{\NCPC^{\mathrm{left}}} = \deg_{\NCPC^{\mathrm{right}}} = \infty$.

For $\mathcal{F}_d^{(n)} = \{x_0,\, x_1 - x_0^d,\dots, x_n - x_{n-1}^d,\, x_n - 1\}$ ($d \ge 2, n \ge 1$), dynamic $\NCPC^{\mathrm{left}}$ derives $x_k = 0$ inductively from $x_{k-1} = 0$ via $d-1$ left multiplications by $x_{k-1}$ at degree~$d$, then $1 = x_n - (x_n - 1)$. For static $\NCNS^{\mathrm{left}}$, descending telescoping
\[
1 \;=\; -(x_n - 1) + \sum_{k=1}^n \bigl(x_{n-1}^{d-1}\cdots x_k^{d-1}\bigr)\bigl(x_k - x_{k-1}^d\bigr) + \bigl(x_{n-1}^{d-1}\cdots x_0^{d-1}\bigr)x_0
\]
(with empty product $= 1$ at $k=n$) achieves degree $(d-1)n + 1$. Conversely, applying the $\F$-algebra homomorphism $\phi : \F\langle x_0,\dots,x_n\rangle \to \F[t]$ defined by $\phi(x_k) := t^{d^k}$ sends every $x_k - x_{k-1}^d \mapsto 0$ and collapses any degree-$D$ two-sided refutation to $A(t)\,t \equiv 1 \pmod{t^{d^n} - 1}$, where $A(t)$ is a linear combination of monomials $\phi(w)$ for words $w = x_{i_1}\cdots x_{i_\ell}$ of length $\ell \le D - 1$. Extracting the constant term modulo $t^{d^n}-1$ forces some word $w$ of length $\ell \le D - 1$ with $\sum_{j=1}^\ell d^{i_j} \equiv -1 \pmod{d^n}$; replacing any occurrence of $x_n$ by $1$ (reducing mod $t^{d^n}-1$) yields $\sum_{i_j \le n-1} d^{i_j} = m\cdot d^n - 1$ for some integer $m \ge 1$. Since the base-$d$ digit sum $s_d(\cdot)$ is subadditive and $s_d(d^{i_j}) = 1$, we get $D - 1 \ge \ell \ge s_d(m\cdot d^n - 1) = s_d(m - 1) + (d-1)n \ge (d-1)n$, proving $\deg_{\NCNS^{\text{2-sided}}} \ge (d-1)n + 1$.

(3) \emph{Exact full two-sided $\ge k^n$ monomial-size separation over every nonzero unital associative ring $R$:} Dynamic $\NCPC^{\mathrm{left}}/R$ derives $x_t$ from $x_{t-1}$ via $k$ left multiplications $a_j x_{t-1}$ (degree~$2$), $k - 1$ additions to form $\sum_{j=1}^k a_j x_{t-1}$, one axiom download of $x_t - \sum_{j=1}^k a_j x_{t-1}$, and one addition ($2k+1$ lines per step; total $(2k+1)n + 3$ lines and $O(k^2 n)$ total monomials), while telescoping with $L_{0,1} = (a_1 + \dots + a_k)^n$ attains equality ($k^n$ monomials, degree $n+1$).

For the full two-sided lower bound over an arbitrary nonzero unital associative ring $R$, let $\Sigma := \{a_1,\dots,a_k\}$ and define the free left $R$-module $W := \bigoplus_{w \in \Sigma^*} R\cdot w$. For each length-$n$ word $u_0 = u_{0,1}\cdots u_{0,n} \in \Sigma^n$, define a unital ring homomorphism $\Theta_{u_0} : R\langle X\rangle \to \mathrm{End}_{\Z}(W)$ by sending each scalar $c \in R$ to left-multiplication $L_c$, each $a_j \in \Sigma$ to left-deletion
\[
\Theta_{u_0}(a_j)(c\cdot a_\ell w) \;:=\; \delta_{j,\ell}\,c\cdot w, \qquad \Theta_{u_0}(a_j)(c\cdot 1) \;:=\; 0 \qquad (c \in R,\ w \in \Sigma^*),
\]
and each $x_t$ ($0 \le t \le n$) to suffix-prepending
\[
\Theta_{u_0}(x_t)(c\cdot w) \;:=\; c\cdot (u_{0,t+1}\cdots u_{0,n} w) \qquad (\text{with }\Theta_{u_0}(x_n) = \mathrm{id}_W).
\]
Directly $\Theta_{u_0}(x_n - 1_R) = 0$, and for every $t \in [n]$ and $c\cdot w \in W$,
\[
\Theta_{u_0}\!\Bigl(\sum_{j=1}^k a_j x_{t-1}\Bigr)(c\cdot w) \;=\; \sum_{j=1}^k \Theta_{u_0}(a_j)\bigl(c\cdot u_{0,t}\cdots u_{0,n} w\bigr) \;=\; c\cdot(u_{0,t+1}\cdots u_{0,n} w) \;=\; \Theta_{u_0}(x_t)(c\cdot w),
\]
so $\Theta_{u_0}(x_t - \sum_{j=1}^k a_j x_{t-1}) = 0$ identically on $W$. Applying $\Theta_{u_0}$ to any full two-sided $\NCNS^{\text{2-sided}}/R$ refutation and evaluating on $1_R\cdot 1 \in W$ therefore kills every non-$x_0$ term, leaving
\[
1_R\cdot 1 \;=\; \sum_{r=1}^{M_0} \Theta_{u_0}(L_{0,r})\,\Theta_{u_0}(x_0)\,\Theta_{u_0}(R_{0,r})(1_R\cdot 1).
\]
Every basis term produced by $\Theta_{u_0}(x_0)\Theta_{u_0}(R_{0,r})(1_R\cdot 1)$ has the form $c\cdot(u_0 w)$ for some $c \in R$ and $w \in \Sigma^*$. Fix any single left-multiplier monomial $p = \ell_s\cdots\ell_1 \in X^*$ ($s \ge 0$) and any $w \in \Sigma^*$. Define the deterministic \emph{height sequence} $h_0 := n$, $h_i := h_{i-1} + (n - t)$ if $\ell_i = x_t$, $h_i := h_{i-1} - 1$ if $\ell_i \in \Sigma$ (note $(h_i)$ depends solely on $p$, not on $u_0$ or $w$), and its running minimum $m_i := \min(h_0,\dots,h_i)$. By induction on $i = 0,1,\dots,s$, whenever $\Theta_{u_0}(\ell_i\cdots\ell_1)(c\cdot u_0 w) \neq 0$, it equals $c\cdot v_i$ for a word $v_i \in \Sigma^*$ of length $h_i + |w|$ whose bottom (rightmost) $m_i + |w|$ letters (whenever $m_i \ge 1$) are $u_{0,n-m_i+1}\cdots u_{0,n} w$. If $\Theta_{u_0}(p)(c\cdot u_0 w) = c\cdot 1$, then $m_s \le h_s = -|w| \le 0$. Because $m_0 = n$ and $m_i$ decreases by at most~$1$ per step, for each $j \in [n]$ there is a unique first index $i_j \in [s]$ (determined solely by $p$) with $m_{i_j-1} = n - j + 1$ and $m_{i_j} = n - j$; at step $i_j$, the word length drops from $(n-j+1)+|w|$ to $(n-j)+|w|$, so $\ell_{i_j} \in \Sigma$ must delete the top letter $u_{0,j}$ of the surviving suffix $u_{0,j}\cdots u_{0,n} w$, forcing $\ell_{i_j} = u_{0,j}$. Hence $s \ge n$ (moreover, every surviving word in the collected product $L_{0,r} x_0 R_{0,r}$ contains $x_0$, and any word of length $\le n$ has fewer than $n$ operators preceding its leftmost $x_0$; since $x_0$ prepends a word of length $n$ while each operator in $X$ decreases word length by at most $1$, every resulting basis word has length $\ge 1$ and hence zero empty-word coefficient under $\Theta_{u_0}$ on $1_R \cdot 1$, forcing collected degree $\ge n + 1$) and each monomial $p \in \bigcup_{r=1}^{M_0}\supp(L_{0,r})$ can contribute a nonzero multiple of $1_R\cdot 1$ for at most \emph{one} target word $u_0(p) := \ell_{i_1}\cdots\ell_{i_n} \in \Sigma^n$. Since $1_R \neq 0_R$ requires a nonzero contribution for all $k^n$ words $u_0 \in \Sigma^n$, we conclude $\sum_{r=1}^{M_0} |L_{0,r}|_{\mathrm{mon}} \ge |\bigcup_{r=1}^{M_0}\supp(L_{0,r})| \ge k^n$.
\end{proof}

\begin{remark}[Monomial size versus formula and commutative size]\label{rem:nc-formula-size}
The exponential lower bound $\ge k^n$ of Theorem~\ref{thm:nc-pc-ns}(3) measures \emph{expanded monomial size} in the free algebra $R\langle X\rangle$ (the input $\mathcal{F}_{\mathrm{exp},k}^{(n)}$ itself has $O(kn)$ monomials): written as an algebraic formula, the static multiplier $(a_1+\dots+a_k)^n$ has size $O(kn)$, and in commuting variables it has at most $\binom{n+k-1}{k-1} = O_k(n^{k-1})$ monomials.
\end{remark}

\section{Memory Lower Bounds for Proofs with Strong Lines}\label{sec:frege-space}

Here we show that even proofs with rich group-product, halfspace, or congruence lines need large working memory on lifted formulas unless they repeatedly load input axioms, proving Theorem~\ref{thm:frege-space} (visualized in Figure~\ref{fig:frege-space-pipeline}). Let $F$ be an unsatisfiable $w_0$-CNF ($\bot \notin F$) on $N$ variables. An \emph{Atserias--Dalmau $D_{\mathrm{AD}}$-extendable family}~\cite{AD08} ($D_{\mathrm{AD}} \ge w_0 \ge 1$) is a non-empty family $\mathcal{H}$ of partial assignments $\alpha : \dom(\alpha) \to \{0,1\}$ ($|\dom(\alpha)| \le D_{\mathrm{AD}}$) that is downward-closed under restriction, falsifies no clause of $F$, and satisfies: whenever $\alpha \in \mathcal{H}$ has $|\dom(\alpha)| < D_{\mathrm{AD}}$ and $i \in [N] \setminus \dom(\alpha)$, there exists $\beta \in \mathcal{H}$ extending $\alpha$ with $\dom(\beta) = \dom(\alpha) \cup \{i\}$.

For a gadget $g : \{0,1\}^B \to \{0,1\}$, in the lifted formula $\Phi := F \circ g$ on $N_{\mathrm{tot}} := N B$ Boolean variables (grouped into $N$ disjoint blocks $\mathbf{y}_1,\dots,\mathbf{y}_N \in \{0,1\}^B$), \emph{each base clause $C \in F$ is downloadable as one semantic block-axiom $C \circ g$} (equivalently, the Boolean predicate $C(g(\mathbf{y}_1),\dots,g(\mathbf{y}_N)) \in \{0,1\}$). In the \emph{full-erasure non-monotone semantic Frege space model} over a gate class $\mathcal{C}$, a refutation $\Pi = (\mathcal{M}_0,\dots,\mathcal{M}_T)$ ($\mathcal{M}_t = \mathcal{A}_t \sqcup \mathcal{D}_t$, $\mathcal{M}_0 = \emptyset$, $\bot \in \mathcal{D}_T$) advances by axiom downloads (adding one block-axiom $C \circ g \in \Phi$ to $\mathcal{A}_t$; total download count $T_{\mathrm{dl}}$), arbitrary erasures, and arbitrary-fan-in sound semantic inferences $\mathcal{M}_t \models C_{\mathrm{new}}$, where each derived line is an arbitrary Boolean function of gates from $\mathcal{C}$. Write $s_{\mathrm{ax}} := \max_t |\mathcal{A}_t|$, let $S_{\mathrm{grp}}$ (resp.\ $S_{\LTF}, S_{\mathrm{lin}}$) denote the peak number of distinct live gates of each type appearing across $\mathcal{D}_t$, let $\Sat(\mathcal{D}_t)$ denote the set of assignments satisfying every line of $\mathcal{D}_t$, and let $\blk(\mathcal{A}_t) \subseteq [N]$ denote the set of base variables whose blocks are mentioned by $\mathcal{A}_t$ (so $|\blk(\mathcal{A}_t)| \le s_{\mathrm{ax}} w_0$).

\begin{figure}[t!]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  font=\footnotesize,
  inb/.style={draw=opengrey, dashed, rounded corners=2.5pt, line width=0.9pt, fill=opengreyfill, align=left, inner sep=4.5pt},
  midb/.style={draw=okgreen!85!black, solid, rounded corners=2.5pt, line width=0.9pt, fill=okgreenfill, align=left, inner sep=4.5pt},
  outb/.style={draw=failred, very thick, double=white, double distance=0.75pt, rounded corners=2.5pt, fill=failredfill, align=left, inner sep=4.5pt},
  arr/.style={-{Stealth[length=2.2mm]}, line width=0.95pt, draw=black!80}
]

\node[draw=black!45, fill=black!3, rounded corners=2.5pt, inner sep=4pt, minimum width=14.90cm, font=\footnotesize\bfseries, align=center] (hdr) at (7.45, 5.90) {%
  Proof-by-Contradiction Pipeline (Thm.~\ref{thm:frege-space}): Small Space \& Few Downloads $\implies p_T > 0$, contradicting $\bot \in \mathcal{D}_T$%
};

\node[inb, text width=4.45cm, minimum height=1.55cm] (g1) at (2.40, 4.46) {%
  \textbf{1a. Group Gates ($\mathcal{G}_D$)}\\[1pt]
  Peter--Weyl SVD (Lem.~\ref{lem:peter-weyl}):\\
  $\nu_{r_0}^{\C}(\Sat(\mathcal{D}_t)) \le (2\Lambda{+}1)^{S_{\mathrm{grp}}}$,\\
  BNS factor $(1-2^{-d})^{K/2^d}$.%
};
\node[inb, text width=4.45cm, minimum height=1.55cm] (g2) at (2.40, 2.34) {%
  \textbf{1b. $\LTF_{W=\infty} \cup \mathrm{lin}_{\Z_q}$}\\[1pt]
  Nisan + Lindsey (Lem.~\ref{lem:ltf-lindsey}):\\
  $|\E[\one_{\Sat(\mathcal{D}_t)}(-1)^{\IP_K}]|$\\
  $\le \frac{\varepsilon_0}{2}\one[S_{\LTF}\ge 1] + 2^{B-K/2}$.%
};

\node[midb, text width=4.25cm, minimum height=2.86cm] (bayes) at (7.60, 3.40) {%
  \textbf{2. Single-Block Stability}\\[2pt]
  Freeze blocks $i \neq i^*$ so each global gate restricts to block~$i^*$.\\[2pt]
  Bayes conditioning shifts $p_t = \Pr_{\mu_{\alpha_t}}[\Sat(\mathcal{D}_t)]$ by:\\
  \textbullet\ $< 6\varepsilon_0$ in Part~(a)\\
  \textbullet\ $\le \frac{68}{63}\varepsilon_0$ in Part~(b).%
};

\node[outb, text width=4.25cm, minimum height=2.86cm] (ad) at (12.60, 3.40) {%
  \textbf{3. Density Contradiction}\\[2pt]
  Maintain $\alpha_t \in \mathcal{H}$ on $\blk(\mathcal{A}_t)$:\\
  inferences \& erasures never lower $p_t$; $\le 2w_0 T_{\mathrm{dl}}$ block edits keep $p_T > 0$, contradicting $\bot \in \mathcal{D}_T$.%
};

\draw[arr] (g1.east) -- (bayes.west |- g1.east);
\draw[arr] (g2.east) -- (bayes.west |- g2.east);
\draw[arr] (bayes.east) -- (ad.west);

\draw[black!45, rounded corners=3pt, line width=0.65pt, fill=white] (0.0, -2.42) rectangle (14.90, 1.32);
\node[font=\footnotesize\bfseries, anchor=west] at (0.28, 1.00) {\textsf{Visualizing Stage 3: Amortized Density Walk $p_t = \Pr_{\mu_{\alpha_t}}[\Sat(\mathcal{D}_t)]$}};

\begin{scope}[shift={(1.30, -1.78)}]
  \fill[okgreenfill!75] (0, 0.66) rectangle (10.2, 2.18);
  \fill[failredfill!45] (0, 0.0) rectangle (10.2, 0.66);

  \draw[okgreen!75!black, dashed, line width=0.8pt] (0, 0.66) -- (10.2, 0.66);
  \draw[black!35, dotted, line width=0.6pt] (0, 2.18) -- (10.2, 2.18);

  \draw[->, black!80, line width=0.8pt] (0, 0) -- (10.45, 0);
  \draw[->, black!80, line width=0.8pt] (0, 0) -- (0, 2.48);
  \node[font=\scriptsize\bfseries, anchor=east] at (-0.12, 2.18) {$1$};
  \node[font=\scriptsize\bfseries, anchor=east] at (-0.12, 0.0) {$0$};
  \node[font=\scriptsize\bfseries, text=okgreen!80!black, anchor=east] at (-0.12, 0.66) {$p_{\min}{>}0$};
  \node[font=\scriptsize\bfseries, rotate=90, anchor=south] at (-0.82, 1.12) {$p_t$};

  \draw[okgreen!85!black, line width=1.45pt]
    (0.0, 2.18) -- (1.30, 2.18) -- (1.30, 1.98)
    -- (2.85, 1.98) -- (2.85, 1.77)
    -- (4.40, 1.77) -- (4.40, 1.57)
    -- (5.95, 1.57) -- (5.95, 1.36)
    -- (7.50, 1.36) -- (7.50, 1.15)
    -- (9.05, 1.15) -- (9.05, 0.94)
    -- (10.2, 0.94);

  \fill[okgreen!85!black] (0.0, 2.18) circle (0.075);
  \fill[okgreen!85!black] (10.2, 0.94) circle (0.075);
  \fill[failred] (10.2, 0.0) circle (0.075);

  \node[font=\scriptsize\bfseries, text=okgreen!80!black, anchor=south west] at (0.65, 2.22) {flat on inference / erasure};
  \draw[->, okgreen!80!black, line width=0.65pt] (2.08, 2.20) -- (2.08, 2.02);

  \node[font=\scriptsize, text=black!80, anchor=west] at (4.72, 1.80) {block edit: drop $\le 6\varepsilon_0$ (or $\frac{68}{63}\varepsilon_0$)};
  \draw[->, black!70, line width=0.65pt] (4.70, 1.76) -- (4.45, 1.67);

  \node[font=\scriptsize\bfseries, text=okgreen!80!black, anchor=west] at (10.55, 0.98) {$p_T \ge p_{\min} > 0$};
  \node[font=\scriptsize\bfseries, text=failred!85!black, anchor=west] at (10.55, 0.14) {$\bot \in \mathcal{D}_T \Rightarrow p_T{=}0$};
  \draw[<->, failred!85!black, line width=0.9pt] (10.02, 0.08) -- (10.02, 0.86);
  \node[font=\scriptsize\bfseries, text=failred!85!black, anchor=east] at (9.90, 0.34) {Contradiction!};

  \node[font=\scriptsize, anchor=north] at (0.0, -0.06) {$t{=}0$};
  \node[font=\scriptsize, anchor=north] at (5.10, -0.06) {proof step $t$ ($\le 2w_0 T_{\mathrm{dl}}$ total block edits)};
  \node[font=\scriptsize, anchor=north] at (10.2, -0.06) {$t{=}T$};
\end{scope}

\end{tikzpicture}%
}
\caption{\textbf{Proof-by-contradiction pipeline and amortized density walk proving Theorem~\ref{thm:frege-space}.} Top: single-block discrepancy bounds from the Peter--Weyl SVD cylinder-norm lemma (Lemma~\ref{lem:peter-weyl}, dashed gray) and Nisan's Greater-Than protocol plus Lindsey's lemma (Lemma~\ref{lem:ltf-lindsey}, dashed gray) feed exact single-block Bayes conditioning stability (solid green) into amortized Atserias--Dalmau density maintenance (double-bordered red). Bottom: assuming small space ($s_{\mathrm{ax}} w_0 \le D_{\mathrm{AD}}$) and few downloads keeps $p_t = \Pr_{\mu_{\alpha_t}}[\Sat(\mathcal{D}_t)]$ non-decreasing across all internal inferences and erasures while dropping by at most $6\varepsilon_0$ (Part~(a)) or $\frac{68}{63}\varepsilon_0$ (Part~(b)) per block edit, leaving $p_T > 0$ in contradiction to $\bot \in \mathcal{D}_T$.}
\label{fig:frege-space-pipeline}
\end{figure}

For $r_0 := d + 1 \ge 2$ and block length $K \ge 1$, partition the $N_{\mathrm{tot}} := N r_0 K$ Boolean variables into $r_0$ global player blocks $\mathbf{y} = (\mathbf{y}^{(1)},\dots,\mathbf{y}^{(r_0)})$ where $\mathbf{y}^{(a)} = (\mathbf{y}_1^{(a)},\dots,\mathbf{y}_N^{(a)}) \in (\{0,1\}^K)^N$, put $\mathbf{y}_i := (\mathbf{y}_i^{(1)},\dots,\mathbf{y}_i^{(r_0)}) \in (\{0,1\}^K)^{r_0}$ for each $i \in [N]$, set $\GIP_{r_0,K}(\mathbf{y}_i) := \bigoplus_{j=1}^K \prod_{a=1}^{r_0} y_{i,j}^{(a)}$, and let $\Phi := F \circ \GIP_{r_0,K}$. In the lifted simple $3$-regular expander Tseitin formula $\Tseitin_2 \circ \GIP_{r_0,K}$ (and $\Tseitin_2 \circ \IP_K$ below), each vertex $v \in V$ can be encoded either as the $4$ lifted Boolean block-clauses for $v$ or as the single degree-$(d+1)$ (resp.\ degree-$2$) algebraic vertex-parity axiom $P_v : \sum_{e \ni v} \GIP_{r_0,K}(\mathbf{y}_e) - \sigma(v) = 0$ over $\F_2$ (total formula size $O_d(N^2)$ for $K = \Theta_d(N)$, resp.\ $O(N^2(\log N)^2)$ for $K = \Theta(N(\log N)^2)$), on which syntactic $\PC/\F_2$ operates directly. Because each bundled parity axiom $P_v$ mentions the same $w_0 = 3$ base blocks $\{e \in E : e \ni v\}$ and every partial assignment $\alpha \in \mathcal{H}$ whose domain covers those $3$ blocks satisfies all $4$ clauses for $v$ and hence satisfies $P_v$, the space--download density proofs below apply with identical constants whether downloads are block-clauses or bundled parity axioms; for decision-DAG refutations with bundled parity-axiom leaves, the same depth bound follows by the signed correlation estimate noted at the end of the proof of Theorem~\ref{thm:frege-space}(a). For the $T = \infty$ depth bound, a \emph{mixed-group decision-DAG refutation} $\Pi$ of $\Phi$ is a rooted directed acyclic graph of arbitrary size whose internal nodes each query one global gate from $\bigcup_{G \in \mathcal{G}_D}\mathrm{GrpProd}_{r_0}^{(\tau)}/G$ (branching on its $\{0,1\}$ outcome) and whose leaves are each labeled by a block-axiom $C_\ell \circ \GIP_{r_0,K}$ ($C_\ell \in F$; or a bundled vertex-parity axiom $P_v$) falsified by every assignment reaching leaf $\ell$; its depth $d_{\mathrm{grp}}$ is the maximum root-to-leaf path length.

\subsection{Peter--Weyl SVD Cylinder-Norm Lemma and Proof of Theorem~\ref{thm:frege-space}(a)}\label{subsec:peter-weyl}

Recall $\mathcal{G}_D := \mathcal{G}_D^{\mathrm{fin}} \cup \mathcal{G}_D^{\mathrm{va}}$, where $\mathcal{G}_D^{\mathrm{fin}}$ consists of all finite groups $G$ with $d_{\max}(G) := \max_{\rho\in\widehat{G}}\dim(\rho) \le D$ and $\mathcal{G}_D^{\mathrm{va}}$ consists of all finite or infinite virtually-abelian groups admitting a normal abelian subgroup $A \trianglelefteq G$ of index $[G:A] \le D$. A global $r_0$-party $\tau$-target group-product gate over $G \in \mathcal{G}_D$ on $(\{0,1\}^{KN})^{r_0}$ is any predicate $\one[g_1(\mathbf{y}^{(-1)})\cdots g_{r_0}(\mathbf{y}^{(-r_0)}) \in S]$, where $\mathbf{y}^{(-a)}$ omits player~$a$'s entire global block $\mathbf{y}^{(a)} \in (\{0,1\}^K)^N$, each $g_a : (\{0,1\}^{KN})^{r_0-1} \to G$ is an arbitrary (unbounded-degree) $G$-valued function, and $|S| \le \tau$. Fixing all blocks $i \neq i^*$ restricts any such global gate to a single-block gate on $(\{0,1\}^K)^{r_0}$ over the same group $G$; moreover, when $D = 1$ (abelian $G$) and $r_0 = d + 1$, every degree-$\le d$ multilinear polynomial over $G$ has every monomial missing at least one of the $d+1$ players and therefore decomposes as $\sum_{a=1}^{r_0} g_a(\mathbf{y}^{(-a)})$, so $\mathcal{G}_1$ subsumes all degree-$\le d$ polynomial-equality gates over arbitrary finite and infinite abelian groups. For $\mathbf{u},\mathbf{v} \in \{0,1\}^K$, write $\Delta(\mathbf{u},\mathbf{v}) := \{j \in [K] : u_j \neq v_j\}$.

\begin{lemma}[Peter--Weyl SVD Cylinder-Norm Lemma]\label{lem:peter-weyl}
For $r_0 = d + 1 \ge 2$ and $f : (\{0,1\}^K)^{r_0} \to \C$, define the multiparty complex cylinder-norm
\[
\nu_{r_0}^{\C}(f) \;:=\; \inf\left\{\sum_{\ell=1}^M |c_\ell| \;:\; f(\mathbf{y}) = \sum_{\ell=1}^M c_\ell \prod_{a=1}^{r_0}\phi_{\ell,a}(\mathbf{y}^{(-a)}),\;\; |\phi_{\ell,a}| \le 1\right\}.
\]
\begin{enumerate}
  \item[\textup{(1)}] $\nu_{r_0}^{\C}$ is subadditive and submultiplicative, $\eta_{r_0,K} := \E_{\mathbf{y}}[(-1)^{\GIP_{r_0,K}(\mathbf{y})}] = (1 - 2^{-d})^K$, and $|\E_{\mathbf{y}}[f(\mathbf{y})(-1)^{\GIP_{r_0,K}(\mathbf{y})}]| \le \nu_{r_0}^{\C}(f)(1 - 2^{-d})^{K/2^d} \le \nu_{r_0}^{\C}(f)\exp(-K/4^d)$.
  \item[\textup{(2)}] For every finite group $G$, every $g_a : (\{0,1\}^K)^{r_0-1} \to G$, and every $S \subseteq G$,
  \[
  \nu_{r_0}^{\C}\!\bigl(\one[g_1(\mathbf{y}^{(-1)})\cdots g_{r_0}(\mathbf{y}^{(-r_0)}) \in S]\bigr) \;\le\; \sqrt{|S|}\, d_{\max}(G)^{r_0-1}.
  \]
  \item[\textup{(3)}] For every (finite or infinite) group $G$ with a normal abelian subgroup $A \trianglelefteq G$ of index $D_0 := [G:A] \le D$, every $g_a$, and every finite $S \subseteq G$ with $|S| \le \tau$,
  \[
  \nu_{r_0}^{\C}\!\bigl(\one[g_1(\mathbf{y}^{(-1)})\cdots g_{r_0}(\mathbf{y}^{(-r_0)}) \in S]\bigr) \;\le\; \min\bigl(\tau,\sqrt{D\tau}\bigr) D^{r_0-1} \;=:\; \Lambda(D,\tau,r_0).
  \]
  \item[\textup{(4)}] Putting $\Lambda := \Lambda(D,\tau,r_0)$, every Boolean combination $E$ of $S_{\mathrm{grp}}$ gates over $\mathcal{G}_D$ obeys $\nu_{r_0}^{\C}(E) \le (2\Lambda + 1)^{S_{\mathrm{grp}}}$, and every sign-cell $\mathcal{R}$ of $d_{\mathrm{grp}}$ such gates obeys $\nu_{r_0}^{\C}(\one_{\mathcal{R}}) \le (\Lambda + 1)^{d_{\mathrm{grp}}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Subadditivity and submultiplicativity are immediate. For a bounded cylinder product $\Phi_m = \prod_{a=1}^{m+1}\phi_a(\mathbf{y}^{(-a)})$ ($|\phi_a| \le 1$) on $m+1$ inputs and $F_{m,M}(\mathbf{y}) := \prod_{j\in M}(-1)^{\prod_{a=1}^{m+1} y_j^{(a)}}$, induction on $m \in \{0,\dots,d\}$ (following~\cite{BNS92}) gives $|\E[\Phi_m F_{m,M}]|^{2^m} \le (1 - 2^{-m})^{|M|}$: at $m=0$, $\Phi_0$ is independent of $\mathbf{y}^{(1)}$ giving $0^{|M|}$ (with $0^0 := 1$); for $m \ge 1$, factoring out $|\phi_1| \le 1$, applying Cauchy--Schwarz over $\mathbf{y}^{(2\dots m+1)}$, expanding the square over two independent copies $\mathbf{u},\mathbf{v} \in \{0,1\}^K$ of $\mathbf{y}^{(1)}$, and raising to power $2^{m-1}$ via Jensen's inequality before invoking the induction hypothesis gives $|\E[\Phi_m F_{m,M}]|^{2^m} \le \E_{\mathbf{u},\mathbf{v}}[(1 - 2^{-(m-1)})^{|M \cap \Delta(\mathbf{u},\mathbf{v})|}] = (1 - 2^{-m})^{|M|}$. Setting $m=d, M=[K]$ proves (1).

(2) Let $\widehat{G}$ be a complete set of irreducible unitary representations $\rho : G \to U(d_\rho)$ ($\sum_{\rho\in\widehat{G}} d_\rho^2 = |G|$, \cite{Ser77}), and set $\widehat{S}(\rho) := \sum_{h\in S}\rho(h)$. By Schur orthogonality and Plancherel,
\[
\one[g \in S] = \frac{1}{|G|}\sum_{\rho\in\widehat{G}} d_\rho \Tr(\widehat{S}(\rho)^*\rho(g)), \qquad \frac{1}{|G|}\sum_{\rho\in\widehat{G}} d_\rho \|\widehat{S}(\rho)\|_F^2 = |S|.
\]
Writing the SVD $\widehat{S}(\rho) = U_\rho\Sigma_\rho V_\rho^*$ ($\Sigma_\rho = \operatorname{diag}(\sigma_{\rho,1},\dots,\sigma_{\rho,d_\rho})$) and substituting $g = g_1\cdots g_{r_0}$, trace cyclicity yields
\[
\Tr(\widehat{S}(\rho)^*\rho(g_1)\cdots\rho(g_{r_0})) \;=\; \sum_{i_1,\dots,i_{r_0}=1}^{d_\rho} \sigma_{\rho,i_1}\,(U_\rho^*\rho(g_1))_{i_1,i_2}\,\rho(g_2)_{i_2,i_3}\cdots (\rho(g_{r_0})V_\rho)_{i_{r_0},i_1}.
\]
Every unitary matrix entry has modulus $\le 1$ and depends only on $\mathbf{y}^{(-a)}$. Summing coefficient moduli and applying Cauchy--Schwarz twice ($\sum_j \sigma_{\rho,j} \le \sqrt{d_\rho}\|\widehat{S}(\rho)\|_F$, then over $\rho\in\widehat{G}$) yields
\[
\nu_{r_0}^{\C}(\one[g_1\cdots g_{r_0}\in S]) \;\le\; \frac{1}{|G|}\sum_{\rho\in\widehat{G}} d_\rho^{r_0}\sum_{j=1}^{d_\rho}\sigma_{\rho,j} \;\le\; \sqrt{|S|}\sqrt{\frac{1}{|G|}\sum_{\rho\in\widehat{G}} d_\rho^2\cdot d_\rho^{2r_0-2}} \;\le\; \sqrt{|S|}\, d_{\max}(G)^{r_0-1}.
\]

(3) Write $H := G/A$ ($|H| = D_0 \le D$) with coset representatives $\{s_t : t \in H\}$, conjugation automorphisms $\phi_t(\alpha) := s_t\alpha s_t^{-1} \in A$, and $2$-cocycle $s_{t_1}s_{t_2} = c(t_1,t_2)s_{t_1t_2}$. Decompose $g_a(\mathbf{y}^{(-a)}) = \alpha_a(\mathbf{y}^{(-a)}) s_{\tau_a(\mathbf{y}^{(-a)})}$ (with $\tau_a : (\{0,1\}^K)^{r_0-1} \to H$) and $S = \bigsqcup_{t\in H}(S_t\cdot s_t)$ ($\sum |S_t| = |S| \le \tau$). Pushing all $s_{\tau_a}$ right (using that $A$ is abelian so conjugation by $s_{t_1}\cdots s_{t_{a-1}}$ equals $\phi_{t_1\cdots t_{a-1}}$ independently of the cocycle factor), writing the abelian group $A$ additively from here on, and setting $\tilde{\alpha}_{a,\mathbf{t}} := \phi_{t_1\cdots t_{a-1}}\circ \alpha_a$ yields
\[
\one[g_1\cdots g_{r_0} \in S] \;=\; \sum_{t\in H}\sum_{\substack{\mathbf{t}\in H^{r_0} \\ t_1\cdots t_{r_0}=t}} \Bigl(\prod_{a=1}^{r_0}\one\bigl[\tau_a(\mathbf{y}^{(-a)}) = t_a\bigr]\Bigr)\,\one\!\Bigl[\sum_{a=1}^{r_0}\tilde{\alpha}_{a,\mathbf{t}}(\mathbf{y}^{(-a)}) \in S_t - C(\mathbf{t})\Bigr],
\]
where $C(\mathbf{t}) \in A$ is the accumulated cocycle constant of $\mathbf{t}$.
For each $\mathbf{t}$ with $S_t \neq \emptyset$, the finitely generated abelian subgroup $\Gamma \le A$ spanned by the finite image of $\tilde{\alpha}_{a,\mathbf{t}}$ and $S_t - C(\mathbf{t})$ decomposes as $\Gamma \cong \Z^s \oplus T$ ($T$ finite abelian); choosing an integer $M > \max\|\pi_{\Z^s}(u - v)\|_\infty$ over all $r_0$-fold sums $u$ of $\tilde{\alpha}_{a,\mathbf{t}}$ and all targets $v \in S_t - C(\mathbf{t})$ projects $\Gamma$ onto the finite abelian quotient $\overline{\Gamma} = (\Z/M\Z)^s \oplus T$ without sending any nonzero difference $u - v$ to~$0$, thereby preserving membership in $S_t - C(\mathbf{t})$. Applying Part~(2) to $\overline{\Gamma}$ ($d_{\max}(\overline{\Gamma}) = 1$) bounds each $\mathbf{t}$-summand by $\sqrt{|S_t|}$, so summing over the $D_0^{r_0-1}$ tuples $\mathbf{t}$ per $t \in H$ gives $\nu_{r_0}^{\C} \le D_0^{r_0-1}\sum_{t\in H}\sqrt{|S_t|} \le D^{r_0-1}\min(\tau,\sqrt{D\tau}) = \Lambda$.

(4) Expanding $E(z) = \sum_{\alpha\in\{0,1\}^{S_{\mathrm{grp}}}} E(\alpha)\prod_{\alpha_u=1} z_u\prod_{\alpha_u=0}(1-z_u)$ with $\nu_{r_0}^{\C}(z_u) \le \Lambda$ and $\nu_{r_0}^{\C}(1-z_u) \le \Lambda + 1$ gives $\nu_{r_0}^{\C}(E) \le (2\Lambda + 1)^{S_{\mathrm{grp}}}$, and a single sign-cell gives $(\Lambda+1)^{d_{\mathrm{grp}}}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:frege-space}(a)]
Assume $s_{\mathrm{ax}} w_0 \le D_{\mathrm{AD}}$. For $\alpha \in \mathcal{H}$, let $\mu_\alpha$ be uniform on $(\{0,1\}^{r_0 K})^N$ conditioned on $\GIP_{r_0,K}(\mathbf{y}_i) = \alpha(i)$ for $i \in \dom(\alpha)$. For any step $t$ and free block $i^* \notin \dom(\alpha)$, fixing all blocks $i \neq i^*$ restricts every global gate over $G_u \in \mathcal{G}_D$ to a single-block gate on block $i^*$ over the same $G_u$. By Lemma~\ref{lem:peter-weyl}(1)--(4), $|\E_{\mu_\alpha}[\one_{\Sat(\mathcal{D}_t)}(-1)^{\GIP_{r_0,K}(\mathbf{y}_{i^*})}]| \le (2\Lambda+1)^{S_{\mathrm{grp}}}(1-2^{-d})^{K/2^d} =: \varepsilon_0$. For $K \ge 2^d$, $\eta_0 := (1-2^{-d})^K \le e^{-1} < \frac{1}{2}$ gives $\frac{2}{1-\eta_0^2} < 3$ and $\eta_0 \le \varepsilon_0$; setting $p := \Pr_{\mu_\alpha}[\Sat(\mathcal{D}_t)]$, $\delta := \E_{\mu_\alpha}[\one_{\Sat(\mathcal{D}_t)}(-1)^{\GIP_{r_0,K}(\mathbf{y}_{i^*})}]$, and $q_b := \Pr_{\mu_\alpha}[\Sat(\mathcal{D}_t) \mid \GIP_{r_0,K}(\mathbf{y}_{i^*}) = b]$, exact Bayes conditioning gives $|q_b - p| \le |q_0 - q_1| = \frac{2}{1-\eta_0^2}|\delta - \eta_0 p| \le \frac{2(\varepsilon_0+\eta_0)}{1-\eta_0^2} < 6\varepsilon_0$ ($b \in \{0,1\}$). We now maintain $\alpha_t \in \mathcal{H}$ with $\dom(\alpha_t) = \blk(\mathcal{A}_t)$ (so $|\dom(\alpha_t)| \le s_{\mathrm{ax}} w_0 \le D_{\mathrm{AD}}$) and track $p_t := \Pr_{\mu_{\alpha_t}}[\Sat(\mathcal{D}_t)]$ from $p_0 = 1$ to $p_T = 0$. Because $\alpha_t \in \mathcal{H}$ covers $\blk(\mathcal{A}_t)$ and falsifies no base clause, every assignment in $\supp(\mu_{\alpha_t})$ satisfies $\mathcal{A}_t$; hence sound semantic inference ($\mathcal{A}_t \cup \mathcal{D}_t \models C_{\mathrm{new}}$) and derived-line erasure never decrease $p_t$. On axiom erasure or download, we first drop removed blocks from $\alpha_t$ (each drop from $\alpha$ to $\alpha'$ changes $p$ by $|q_b - p'| < 6\varepsilon_0$, by the single-block bound applied at $\alpha'$) and then extend $\alpha_t \in \mathcal{H}$ to any newly downloaded blocks (each extension changes $p$ by $< 6\varepsilon_0$). Since each of the $T_{\mathrm{dl}}$ downloads introduces at most $w_0$ blocks, there are at most $w_0 T_{\mathrm{dl}}$ extensions and at most $w_0 T_{\mathrm{dl}}$ drops, yielding $0 = p_T \ge 1 - 12 w_0 T_{\mathrm{dl}}\varepsilon_0$.

For a connected simple $3$-regular $\eta$-edge-expander $\Tseitin_2$ ($w_0 = 3, N = \frac{3}{2}|V| \ge 6$, where $|\partial(S)| \ge \eta|S|$ for every $|S| \le |V|/2$), every balanced cut $|V|/3 \le |S| \le 2|V|/3$ has $|\partial(S)| \ge \frac{\eta|V|}{3}$, so resolution width is at least $\frac{\eta |V|}{3} = \frac{2\eta N}{9}$ by Ben-Sasson--Wigderson~\cite{BW01}, giving an Atserias--Dalmau extendable family~\cite{AD08} with $D_{\mathrm{AD}} = \lceil\frac{2\eta N}{9}\rceil - 1 = \Omega(N)$; with $K = \lceil 4^{d+1}N\rceil$, $T_{\mathrm{dl}} \le 2^N$ gives $36\cdot 2^N e^{-4N} < 2^{-3N}$ (since $e^4 > 32$ and $2^6 = 64 > 36$), forcing $S_{\mathrm{grp}} > \frac{3N}{\log_2(2\Lambda+1)}$, whereas summing the $|V| = \frac{2}{3}N$ lifted vertex-parity polynomials in $\F_2[\mathbf{y}]$ via one running accumulator refutes $\Phi$ in degree $d+1$, line space~$3$, and $O(K N^2) = O_d(N^3)$ total monomial occurrences. Finally, for an arbitrary-size mixed-group decision-DAG refutation $\Pi$, walking root-to-leaf under $\mu = \Unif((\{0,1\}^{r_0 K})^N)$ and choosing at each internal node the outgoing branch maximizing conditional probability given the prefix sign-cell traces a path $\pi$ to a leaf $\ell$ whose path sign-cell $\mathcal{R}_\pi$ (the intersection of the $\le d_{\mathrm{grp}}$ gate outcomes along $\pi$, a subset of the inputs reaching $\ell$) obeys $\Pr_\mu[\mathcal{R}_\pi] \ge 2^{-d_{\mathrm{grp}}}$ and falsifies the leaf axiom. If leaf $\ell$ is labeled by a block-clause $C_\ell \circ \GIP_{r_0,K}$ (non-empty since $\bot \notin F$), picking $i^* \in \blk(C_\ell)$ makes $\GIP_{r_0,K}(\mathbf{y}_{i^*})$ constant on $\mathcal{R}_\pi$, so conditioning on all blocks $i \neq i^*$ and applying Lemma~\ref{lem:peter-weyl}(1),(4) gives $2^{-d_{\mathrm{grp}}} \le \Pr_\mu[\mathcal{R}_\pi] = \bigl|\E_\mu\bigl[\one_{\mathcal{R}_\pi}(-1)^{\GIP_{r_0,K}(\mathbf{y}_{i^*})}\bigr]\bigr| \le (\Lambda + 1)^{d_{\mathrm{grp}}} e^{-K/4^d}$; if leaf $\ell$ is labeled by a bundled vertex-parity axiom $P_v$ on $\Tseitin_2 \circ \GIP_{r_0,K}$, then $\prod_{e \ni v}(-1)^{\GIP_{r_0,K}(\mathbf{y}_e)} = (-1)^{1+\sigma(v)}$ identically on $\mathcal{R}_\pi$, so fixing one incident edge $e^* \ni v$ and conditioning on all blocks $i \neq e^*$ yields the same bound $2^{-d_{\mathrm{grp}}} \le \Pr_\mu[\mathcal{R}_\pi] = \bigl|\E_\mu\bigl[\one_{\mathcal{R}_\pi}\prod_{e \ni v}(-1)^{\GIP_{r_0,K}(\mathbf{y}_e)}\bigr]\bigr| \le (\Lambda + 1)^{d_{\mathrm{grp}}} e^{-K/4^d}$ by Lemma~\ref{lem:peter-weyl}. In both encodings, $d_{\mathrm{grp}} \ge \frac{K}{4^d\ln(2(\Lambda+1))}$.
\end{proof}

\subsection{Unbounded-Weight Halfspaces and Proof of Theorem~\ref{thm:frege-space}(b)}\label{subsec:unbounded-ltf}

Here $\IP_K(\mathbf{u}_i,\mathbf{v}_i) := \bigoplus_{j=1}^K u_{i,j} v_{i,j}$ on global player blocks $(\mathbf{u},\mathbf{v}) \in \{0,1\}^{KN} \times \{0,1\}^{KN}$; $\LTF_{W=\infty}$ denotes the class of all real-weight linear threshold predicates $\one[a^\top \mathbf{u} + b^\top \mathbf{v} \ge \theta]$ ($a,b \in \R^{KN}, \theta \in \R$); and $\mathrm{lin}_{\Z_q}$ denotes the class of modular linear congruences $\one[a^\top \mathbf{u} + b^\top \mathbf{v} \equiv c \pmod q]$ ($a,b \in \Z_q^{KN}, c \in \Z_q$). Fixing all blocks $i \neq i^*$ restricts each global gate to a single-block gate on $\{0,1\}^K \times \{0,1\}^K$ of the same class. Both real halfspaces and modular congruences admit small two-party randomized communication protocols (via Nisan~\cite{Nis93} and direct $\lceil\log_2 q\rceil$-bit transmission), placing lines built from them within the general low-communication length--space framework of Huynh--Nordstr\"om~\cite{HN12} and G\"o\"os--Pitassi~\cite{GooP18}; Theorem~\ref{thm:frege-space}(b) provides an explicit closed-form trade-off parameterized by axiom download count $T_{\mathrm{dl}}$ (allowing unlimited zero-download internal inferences) and Atserias--Dalmau extendability on expander $\Tseitin_2 \circ \IP_K$, separating these systems from degree-$2$, line-space-$3$ $\PC/\F_2$. Recall $B_{\mathrm{GT}}(K+1,\delta') := \lceil\log_2(K+2)\rceil(\lceil\log_2(\lceil\log_2(K+2)\rceil/\delta')\rceil + 1) + 1$.

\begin{lemma}[Unbounded-Weight Halfspace Discrepancy]\label{lem:ltf-lindsey}
For any $K \ge 1$ and $Q \ge 2$, the following single-block communication and discrepancy bounds hold.
\begin{enumerate}
  \item[\textup{(1)}] For every real halfspace $G(u,v) = \one[a^\top u + b^\top v \ge \theta]$ (with arbitrary $a,b \in \R^K$ and $\theta \in \R$) and every $\delta' \in (0,1)$, there is a public-coin two-party protocol $\mathcal{P}_G$ exchanging at most $B_{\mathrm{GT}}(K+1,\delta')$ bits with $\Pr_\omega[\mathcal{P}_G(u,v;\omega) \neq G(u,v)] \le \delta'$ for all $u,v \in \{0,1\}^K$.
  \item[\textup{(2)}] For any Boolean function $E : \{0,1\}^K \times \{0,1\}^K \to \{0,1\}$ of $S_{\LTF}$ real halfspaces and $S_{\mathrm{lin}}$ congruences mod $q \le Q$ and any $\varepsilon_0 \in (0,1)$, putting $B := B'_{\LTF} + S_{\mathrm{lin}}\lceil\log_2 Q\rceil$ where $B'_{\LTF} := 0$ if $S_{\LTF} = 0$ and $B'_{\LTF} := S_{\LTF} B_{\mathrm{GT}}(K+1, \frac{\varepsilon_0}{2S_{\LTF}})$ if $S_{\LTF} \ge 1$, we have
  \[
  \bigl|\E_{u,v}\bigl[E(u,v)(-1)^{\IP_K(u,v)}\bigr]\bigr| \;\le\; \frac{\varepsilon_0}{2}\one[S_{\LTF}\ge 1] + 2^{B - K/2}.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Sort the distinct values $r_0 < r_1 < \dots < r_{M-1}$ ($M \le 2^K$) of $\{a^\top u : u \in \{0,1\}^K\}$. Alice maps $u$ to the rank $x(u) \in \{0,\dots,M-1\}$ with $a^\top u = r_{x(u)}$; Bob maps $v$ to the least $y(v) \in \{0,\dots,M-1\}$ with $r_{y(v)} + b^\top v \ge \theta$ (or $M$ if none exists). Then $G(u,v) = \one[x(u) \ge y(v)]$ reduces exactly to Greater-Than on $(K+1)$-bit integers. Binary search on the first differing bit takes $R = \lceil\log_2(K+2)\rceil$ rounds, with Alice sending $r = \lceil\log_2(R/\delta')\rceil$ public-coin inner products mod~$2$ and Bob replying $1$ bit per round, plus $1$ final bit from Alice (following Nisan~\cite{Nis93}), totaling $\le B_{\mathrm{GT}}(K+1,\delta')$ bits and error $\le \delta'$ by a union bound.

(2) Run Part~(1) with $\delta' = \frac{\varepsilon_0}{2S_{\LTF}}$ on each halfspace and have Alice send $a_j^\top u \bmod q_j$ in $\lceil\log_2 q_j\rceil \le \lceil\log_2 Q\rceil$ bits for each congruence. For each fixed coin tape $\omega$, the transcript partitions $\{0,1\}^K \times \{0,1\}^K$ into $\le 2^B$ rectangles, inside each of which Bob carves out one accepting sub-rectangle $A_\tau \times B_\tau^{(1)}$. By Lindsey's lemma~\cite{CG88} ($\|(-1)^{\IP_K}\|_{2\to 2} = 2^{K/2}$), each sub-rectangle contributes $\le 2^{-K/2}$, so summing over $\le 2^B$ rectangles and averaging over $\omega$ gives (2).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:frege-space}(b)]
Note first that $T_{\mathrm{dl}} \ge 1$ for any valid refutation (since $\mathcal{M}_0 = \emptyset$ and $\emptyset \not\models \bot$, so $\log_2(8w_0 T_{\mathrm{dl}})$ is well-defined). Suppose $s_{\mathrm{ax}} w_0 \le D_{\mathrm{AD}}$ and the stated inequality fails; clearly $S_{\LTF} + S_{\mathrm{lin}} \ge 1$ by $D_{\mathrm{AD}}$-extendability. Put $\varepsilon_0 := \frac{1}{4w_0 T_{\mathrm{dl}}} \le \frac{1}{4}$; then $2B + 2\log_2(2/\varepsilon_0) \le K$ implies both $2^{B - K/2} \le \frac{\varepsilon_0}{2}$ and $\eta_0 := 2^{-K} \le \frac{\varepsilon_0^2}{4} \le \frac{\varepsilon_0}{16} \le \frac{1}{64}$. By Lemma~\ref{lem:ltf-lindsey}(2), at every step the single-block discrepancy $\delta := \E_{\mu_\alpha}[\one_{\Sat(\mathcal{D}_t)}(-1)^{\IP_K(\mathbf{y}_{i^*})}]$ obeys $|\delta| \le \varepsilon_0$. Letting $p := \Pr_{\mu_\alpha}[\Sat(\mathcal{D}_t)]$ and $q_b := \Pr_{\mu_\alpha}[\Sat(\mathcal{D}_t) \mid \IP_K(\mathbf{y}_{i^*}) = b]$ (with $\Pr[\IP_K = b] = \frac{1 + (-1)^b\eta_0}{2}$), exact Bayes conditioning gives
\[
|q_b - p| \;=\; \frac{|\delta - \eta_0 p|}{1 + (-1)^b \eta_0} \;\le\; \frac{\varepsilon_0 + \eta_0}{1 - \eta_0} \;\le\; \frac{\varepsilon_0 + \varepsilon_0/16}{1 - 1/64} \;=\; \frac{68}{63}\,\varepsilon_0 \qquad (b \in \{0,1\}).
\]
Running the amortized Atserias--Dalmau density maintenance of Part~(a) (at most $2w_0 T_{\mathrm{dl}}$ total extensions and drops, with $2w_0 T_{\mathrm{dl}}\varepsilon_0 = \frac{1}{2}$) yields $p_T \ge 1 - 2w_0 T_{\mathrm{dl}}\cdot\frac{68}{63}\varepsilon_0 = \frac{29}{63} > 0$, contradicting $\bot \in \mathcal{D}_T$. On expander $\Tseitin_2 \circ \IP_K$ with $K = C N (\log N)^2$, $Q = N^b$, and $T_{\mathrm{dl}} \le N^{O(1)}$, if $S_{\LTF} \ge N$ the claimed bound holds trivially; otherwise if $S_{\LTF} = 0$ then $B_{\LTF} = 0$, while for $1 \le S_{\LTF} < N$ we have $B_{\mathrm{GT}}(K+1, \frac{1}{8w_0 S_{\LTF} T_{\mathrm{dl}}}) = O((\log N)^2)$, forcing $s_{\mathrm{ax}} = \Omega(N)$ or $S_{\LTF}(\log N)^2 + S_{\mathrm{lin}}\log N = \Omega(N(\log N)^2)$, whereas summing the $|V|$ degree-$2$ lifted vertex-parity polynomials in $\PC/\F_2$ refutes $\Phi$ in degree~$2$ and line space~$3$.
\end{proof}

\section{Discussion and Conjectures}\label{sec:discussion}

The two theorems of Sections~\ref{sec:nc-pc-ns} and~\ref{sec:frege-space} draw sharp boundaries for expanded non-commutative algebraic certificates and for full-erasure semantic Frege systems with bounded-irrep group-product or halfspace-plus-congruence gates. Both boundaries point directly to natural stronger separations that we formulate as conjectures.

\medskip\noindent\textbf{Conjecture 4.1 (Super-Polynomial Formula-Size Static Nullstellensatz Lower Bounds).}
Theorem~\ref{thm:nc-pc-ns}(3) separates static full two-sided $\NCNS^{\text{2-sided}}/R$ from dynamic $\NCPC^{\mathrm{left}}/R$ exponentially ($\ge k^n$ versus $O(k^2 n)$) in \emph{expanded monomial size} across every nonzero unital associative ring $R$, whereas the static multiplier $(a_1 + \dots + a_k)^n$ collapses to an $O(kn)$-size algebraic formula (Remark~\ref{rem:nc-formula-size}). We conjecture that over every field $\F$, there exist explicit polynomial-size systems of non-commutative equations admitting polynomial-size dynamic $\NCPC^{\mathrm{left}}/\F$ refutations for which every static $\NCNS^{\text{2-sided}}/\F$ refutation requires super-polynomial \emph{non-commutative algebraic formula size} (so that dynamic versus static separation persists beyond expanded monomials into Nisan's~\cite{Nis91} algebraic formula model).

\medskip\noindent\textbf{Conjecture 4.2 (Full-Erasure Space--Download Trade-Offs Beyond Bounded-Irrep Groups).}
In Theorem~\ref{thm:frege-space}(a) and Lemma~\ref{lem:peter-weyl}, the cylinder-norm bound $\Lambda$ is completely independent of $|G|$, depending only on the maximum irreducible representation dimension $d_{\max}(G)$ (or the abelian index $[G:A]$). We conjecture that on $3$-regular expander $\Tseitin_2 \circ \GIP_{r_0,K}$ with suitable polynomial block length $K$, comparable full-erasure space--download trade-offs and linear decision-DAG depth lower bounds persist even for non-virtually-abelian group families of unbounded irreducible representation dimension---specifically, for multiparty number-on-forehead group-product gates over the alternating groups $A_k$ as $k \to \infty$ (with a fixed target count $\tau$ and polynomial download count $T_{\mathrm{dl}}$).

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.

{\raggedright}

\end{document}